\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=15.8cm,textheight=22.8cm,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,tikz}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Coefficientwise positivity for Jack and Macdonald products near a dominant row},pdfauthor={Mingchang Liu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\begin{document}
\title[Positivity for Jack and Macdonald products]{Coefficientwise positivity for Jack and Macdonald products near a dominant row}
\author{Mingchang Liu}
\date{}
\begin{abstract}
We prove Stanley's coefficientwise positivity conjecture and its Macdonald
analogue for two-row multipliers whose first part, after removal of forced
pairs, exceeds the largest remaining row growth by one. The second part
and the Littlewood--Richardson multiplicity are unbounded. Reflection at
a longest row and two triangular recurrences give a positive expansion
in the original hooks. Equal partial sums of sorted growths and multiplier
parts extend the result to multipliers of arbitrary length. An exact
computation treats further blocks of size at most six for Jack polynomials
and five for Macdonald polynomials.
\end{abstract}
\maketitle

\section{Introduction}

Let $J_\lambda^{(\alpha)}$ denote the integral Jack symmetric function.
Stanley conjectured that
\[
 g_{\mu\nu}^{\lambda}(\alpha)
 =\langle J_\mu^{(\alpha)}J_\nu^{(\alpha)},J_\lambda^{(\alpha)}\rangle_\alpha
 \ \in\ \mathbb N[\alpha]
\]
for all partitions $\mu,\nu,\lambda$ \cite[Conjecture~8.3]{Stanley}.
Here $\mathbb N$ includes zero. Throughout, $\mu\subseteq\lambda$ and
$n=|\lambda|=|\mu|+|\nu|$.
For the integral Macdonald functions write
\[
 G_{\mu\nu}^{\lambda}(Q,T)=\langle J_\mu J_\nu,J_\lambda\rangle_{Q,T},
 \qquad
 \mathcal G_{\mu\nu}^{\lambda}(\alpha,\gamma)=
 \left.\frac{G_{\mu\nu}^{\lambda}(Q,T)}{(1-T)^{2n}}\right|_{Q=1+\alpha\gamma,\ T=1+\gamma}.
\]
Ben Dali and D'Adderio \cite[\S5.2.2, Conjecture~3]{BD} conjectured that
$\mathcal G_{\mu\nu}^{\lambda}\in\mathbb N[\alpha,\gamma]$.
Its value at $\gamma=0$ is $g_{\mu\nu}^{\lambda}(\alpha)$.

For a one-row multiplier both conjectures follow from the Pieri rule.
Consider a horizontal strip $\lambda/\mu$, so each column contains at most one new cell.
Write $M$ for the largest row growth $\lambda_i-\mu_i$, and $K$ for the sum of the others.
A two-row multiplier $\nu$ must have $\nu_1\ge M$ for the coefficient to be nonzero.
At equality a longest row splits off and the remaining multiplier is a single row.
We treat the first case in which that splitting need not occur.

\begin{theorem}\label{thm:main}
Suppose that every column of $\lambda/\mu$ has height at most two.
Let $k$ be the number of columns of height two. Count only the cells in columns of height one,
let $M$ be the largest such row count and let $K$ be the sum of the other counts.
If $2\le K\le M+2$ and
\[
                  \nu=(M+1+k,K-1+k),
\]
then there are polynomials $H_i\in\mathbb N[Q,T]$ such that
\begin{equation}\label{eq:strong}
 G_{\mu\nu}^{\lambda}(Q,T)=
 \sum_{i=0}^{2n}(Q-1)^i(T-1)^{2n-i}H_i(Q,T).
\end{equation}
In particular both positivity conjectures hold for these triples.
\end{theorem}

Indeed the normalized specialization of the $i$th summand is
$\alpha^i H_i(1+\alpha\gamma,1+\gamma)$.
Columns of height greater than two force zero for every two-row multiplier.
A column of height two contributes one cell to each of two successive horizontal strips.
We add the upper cell to $\mu$ and remove the lower cell from $\lambda$
in each such column, reducing each part of $\nu$ by $k$. We keep all
surviving cells in their original positions.

For example, take $d\ge3$ and
\[
 \mu=(d,d-1,\ldots,1),\qquad \lambda=(2d,d,d-1,\ldots,1),
 \qquad \nu=(d+1,d-1).
\]
The horizontal strip has row growths $d,1^d$. Its ordinary
Littlewood--Richardson coefficient is
\[
 c_{\mu\nu}^{\lambda}
 =[z^{d-1}](1-z)(1+z+\cdots+z^d)(1+z)^d=d .
\]
In fact the skew Schur function is $h_d h_1^d$, and the difference of two consecutive
weight multiplicities extracts the two-row coefficient.
Neither input is a hook or a rectangle, and the multiplicity grows without bound.

\subsection*{Other shapes}
There are two ways to use the theorem more than once. One reads a skew diagram by
depth within its columns. At an equality in the column bound, the first few horizontal
strips fill a prescribed diagram. Theorem~\ref{thm:depth} treats the resulting groups
of one or two strips. Corollary~\ref{cor:active} allows us first to remove
full columns on the growing rows. The other method sorts the row growths. The rows grouped
together in this way may be interleaved in the original diagram.

Write $s_i=\lambda_i-\mu_i$, $\eta=s^\downarrow$ for the decreasing rearrangement,
and pad by zeros. We use $\eta\preceq\nu$ for dominance, meaning
$\sum_{i\le j}\eta_i\le\sum_{i\le j}\nu_i$ for each $j$, with equal totals.
If this fails the coefficient vanishes.

\smallskip\noindent\textbf{Residual blocks.}
Cut the two lists at any chosen equalities of partial sums, including
their common end. Break ties among growths arbitrarily. In each block
$B$ subtract the least part $T_B$ of the segment $\nu_B$ from both lists,
giving
\[
 \rho=\nu_B-(T_B^{|B|}),\qquad a_i=s_i-T_B\quad(i\in B).
\]
We keep the $a_i$ in diagram order. Dominance gives $0\le a_i\le w=\rho_1$.
Discard zero growths with the corresponding trailing zeros of $\rho$,
and split off any growth $w$ with a part $w$. These too are cuts at
equality. Repeat until each nonempty block has $\ell$ rows with
$0<a_i<w$ and $\rho_\ell=0$. Empty blocks require no test.

\begin{theorem}\label{thm:blocks}
Suppose $\eta\preceq\nu$. Assume there is a choice of cuts as above so that
each nonempty remaining block, with $\ell$ positive growths and $0<a_i<w$,
satisfies one of the following conditions, either as given or after replacing
$\rho$ and $(a_i)$ simultaneously by
\[
       (w-\rho_\ell,\ldots,w-\rho_1),\qquad (w-a_i)_{i=1}^{\ell}.
\]
\begin{enumerate}
\item The partition is $(w)$.
\item The partition is $(w,v)$, $1\le v\le w$, and the largest growth is $w-1$.
\end{enumerate}
Then $\mathcal G_{\mu\nu}^{\lambda}\in\mathbb N[\alpha,\gamma]$ and
$g_{\mu\nu}^{\lambda}\in\mathbb N[\alpha]$. There is no restriction on the
spacing of the rows or on the number of blocks.
\end{theorem}

The width $w$ stays fixed under complementation. Here we prove the
sign after translation. Some products in the proof factor into
cyclotomic polynomials, whose conjugate roots give the required sign
after shifting by one. We do not claim \eqref{eq:strong} for these blocks.

\begin{theorem}[Computer-assisted extension]\label{thm:finite}
For the Jack conclusion of Theorem~\ref{thm:blocks} one may also admit any residual
block of total size $|\rho|\le6$. For the Macdonald conclusion one may admit
any residual block of total size $|\rho|\le5$.
\end{theorem}
These bounds refer to the reduced partition before any optional complementation.
In particular they allow the other input to be arbitrarily large. The computations
enter only in Theorem~\ref{thm:finite}.

\subsection*{Relation to earlier work}
At classical multiplicity one, Stanley's stronger conjecture
\cite[Conjecture~8.5]{Stanley} asks for a product of hooks.
Naqvi \cite{Naqvi} proved this for triples of length at most three,
and Alexandersson and Mickler \cite{AM} treated rectangular unions.
Matveev and Wei \cite{MW} obtained a product formula under a Kostka
multiplicity-one hypothesis. Safonkin has announced a formula for the general
multiplicity-one Macdonald coefficient \cite{Saf} and proved a product rule for two
rectangles \cite{Rect}. Mickler's work on windowing and factorization \cite{Mickler}
also addresses the effect of reducing a diagram. The StanleyConjecture project
\cite{Project} reports a proof of \eqref{eq:strong} for hook inputs, subject to the
external results listed there. We use their form of the expansion.
The hook theorem too allows unbounded multiplicity. Its intersection with
our two-row family includes $K=2$ and $k=0$.

\subsection*{The sign problem}
Reflecting a longest row interchanges its endpoints with a shift. For the
multiplier in Theorem~\ref{thm:main}, this reduces a large coefficient extraction
to a sum with one distinguished term of the wrong sign. We evaluate that sum in
two opposite orders. Subtracting a common value in each of the resulting
triangular arrays leaves differences on nested intervals. This nesting assigns
each denominator to a distinct hook. A second difficulty occurs when blocks
are put back together. The monic coefficients factor after division by a reference
coefficient, but that division need not preserve signs. We keep track of which
hooks are still available at each equality and at each overlap of adjacent rows.

\section{Pieri coefficients and the two-letter reduction}\label{sec:pieri}

We write $Q,T$ for Macdonald's $q,t$ \cite[Chapter VI, \S\S2--7]{Mac}. The squared norm of
$p_\xi$ is $z_\xi\prod_i(1-Q^{\xi_i})/(1-T^{\xi_i})$, where
$z_\xi=\prod_{j\ge1}j^{m_j}m_j!$ for the multiplicities of the parts.
For a cell $u$ of arm $a$ and leg $l$ in $\tau$, set
\[
 L_\tau(u)=1-Q^aT^{l+1},\qquad U_\tau(u)=1-Q^{a+1}T^l,\qquad
 b_\tau(u)=L_\tau(u)/U_\tau(u).
\]
Write $C_\tau,C'_\tau,b_\tau$ for their respective products and $b_j=b_{(j)}$.
The monic function $P_\tau$ has dual $b_\tau P_\tau$ and integral form
$J_\tau=C_\tau P_\tau$. Thus for $f_\nu=f_\nu(\mu,\lambda)=[P_\lambda]P_\mu P_\nu$,
\begin{equation}\label{eq:integral}
 G_{\mu\nu}^{\lambda}=C_\mu C'_\lambda C_\nu f_\nu .
\end{equation}
This belongs to $\mathbb Z[Q,T]$. Indeed, the scalar product with $J_\lambda$
is the ordinary Hall pairing with $J_\lambda[X(1-Q)/(1-T)]$, where the
substitution on $p_j$ multiplies it by $(1-Q^j)/(1-T^j)$.
By Macdonald duality this last function is $\omega J_{\lambda'}(X;T,Q)$
with $\omega$ the ordinary involution. Now use integrality of $J$ in the
monomial basis \cite[Proposition~8.1]{HHL}.
Duality also transposes the three partitions in $G$ upon exchanging $Q,T$.
The limit $T\to1$, $(Q-1)/(T-1)\to\alpha$ gives the Jack pairing after
division by $(1-T)^{2n}$, by the monic limit and the displayed hooks.

For later use put
\[
 [z]=z-1,\qquad (z)_j=\prod_{h=0}^{j-1}[Q^hz],\qquad
 x_i=Q^{\mu_i}T^{-i},\quad y_i=Q^{\lambda_i}T^{-i}.
\]
In particular $b_j=(T)_j/(Q)_j$. The horizontal Pieri weight for adding
$\lambda/\mu$ by multiplication by $b_mP_{(m)}$, $m=\sum_i s_i$, is
\begin{align}
 \phi(x,y)&=\prod_{c:\lambda'_c>\mu'_c}
       \prod_{i\le\lambda'_c} b_\lambda(i,c)/b_\mu(i,c) \label{eq:phi}\\
 &=\prod_i b_{s_i}\prod_{i<j}
 \frac{(T y_i/y_j)_{s_j}(Qx_i/(T y_j))_{s_j}}
 {(Q y_i/y_j)_{s_j}(x_i/y_j)_{s_j}}. \label{eq:phi-product}
\end{align}
An absent cell has $b_\mu(i,c)=1$.
The second expression groups the old cells above each growing row.
In the vertical rule for multiplication by $e_j$, if $I$ is the set of
$j$ rows receiving a cell, the coefficient is
\begin{equation}\label{eq:vertical}
  \prod_{\substack{i<k\\ i\notin I,\ k\in I}}V(x_i/x_k),
 \qquad V(z)=\frac{[z/T][Tz/Q]}{[z][z/Q]} .
\end{equation}
At the first step violating weak decrease an adjacent factor is $V(T)=0$.
Denominators are regular since a ratio of different rows has a nonzero power of $T$.

Multiply the Cauchy kernel in an alphabet $X$ of $h$ letters by $P_\mu$
in the other alphabet and extract $P_\lambda$. This gives
\begin{equation}\label{eq:chain}
 S_{\mu,\lambda}(X):=\sum_{\ell(\rho)\le h}b_\rho f_\rho P_\rho(X)
 =\sum_{\mu=\xi^0\subseteq\cdots\subseteq\xi^h=\lambda}
 \prod_{j=1}^h\phi_{\xi^j/\xi^{j-1}}X_j^{|\xi^j|-|\xi^{j-1}|},
\end{equation}
where each step is horizontal. In particular $h$ letters cannot fill
a column of height greater than $h$.

\begin{lemma}\label{lem:top}
The highest component of $P_\rho(X,Y)$ in the first $k$ variables $X$
has degree $\rho_1+\cdots+\rho_k$ and equals
$P_{(\rho_1,\ldots,\rho_k)}(X)P_{(\rho_{k+1},\ldots)}(Y)$,
provided $\rho$ fits the combined alphabet.
\end{lemma}
\begin{proof}
Apply \eqref{eq:chain} from the empty partition to $\rho$.
A column can receive at most $k$ cells in the first $k$ steps, so attaining
the bound forces the first $k$ rows to be complete. Thereafter their arms
stay fixed. The factors in \eqref{eq:phi} telescope on these rows and
convert their initial $b$-product to the one in $\rho$. The remaining
factors are exactly those of the lower rows considered alone. Division by
$b_\rho$ gives the formula.
\end{proof}

\subsection{Rows of fixed length}
Call a row active if it grows. On an inactive row the same telescoping
leaves $b_\lambda(i,c)/b_\mu(i,c)$ in each changing column containing that
row. Omit these factors in \eqref{eq:chain} to define
$\phi^{\rm act}$ and $f_\rho^{\rm act}$, retaining the actual row indices
in $x_i,y_i$. A fixed row cannot block an otherwise possible step, since
the final lengths below it never exceed its length.
For a horizontal strip we shall need just the following part of
\eqref{eq:integral}, with signs reversed on the hooks,
\begin{equation}\label{eq:visible}
 B^{\rm act}(\mu,\lambda;\rho)=
 (-1)^{|\rho|} C_\rho f_\rho^{\rm act}
 \prod_{\substack{i<j\\ i,j\ \rm active}}
 (x_i/y_j)_{s_j}(Qy_i/y_j)_{s_j}.
\end{equation}
Indeed the two strings are the negatives of the individual $L_\mu$ and
$U_\lambda$ hooks in row $i$ above the new cells of row $j$.

\begin{lemma}\label{lem:doubles}
Suppose each column has at most two new cells. In the $k$ double columns
add the upper cell to $\mu$ and delete the lower one from $\lambda$.
For the resulting diagrams $\widehat\mu,\widehat\lambda$ one has
\[
 S_{\mu,\lambda}(u,v)=A(uv)^k S_{\widehat\mu,\widehat\lambda}(u,v),
\]
where $A$ is the ratio of the weights at any common intermediate partition.
\end{lemma}
\begin{proof}
Put $k_i=(\lambda_{i+1}-\mu_i)_+$ and $k_0=0$.
The interlacing conditions on the intermediate partition $\zeta$ are
exactly
\[
 \widehat\mu_i=\mu_i+k_i\le\zeta_i\le
 \lambda_i-k_{i-1}=\widehat\lambda_i .
\]
These intervals are nonempty since $\lambda_{i+2}\le\mu_i$. They
are unchanged by the operation, which removes one cell per step in
each double column.

To compare weights put $z_i=Q^{\zeta_i}T^{-i}$ and use
$\mathcal F(w)=\prod_{h\ge0}(1-Q^{h+1}w)/(1-TQ^hw)$,
initially for $|Q|<1$. Its shift quotient is $[Tw]/[Qw]$.
In \eqref{eq:phi-product} the factor at $i<j$ is
\[
 \frac{\mathcal F(y_i/x_j)\mathcal F(x_i/(T y_j))}
      {\mathcal F(y_i/y_j)\mathcal F(x_i/(T x_j))}.
\]
The diagonal factor is $\mathcal F(y_i/x_i)/\mathcal F(1)$.
In $\phi(x,z)\phi(z,y)$ the only factors mixing $z_a$ with $x_i$
or $y_{i+1}$ are therefore
\[
 \begin{cases}
 \mathcal F(z_a/x_i)\mathcal F(z_a/(T y_{i+1})),&a\le i,\\
 \mathcal F(x_i/(Tz_a))\mathcal F(y_{i+1}/z_a),&a>i.
 \end{cases}
\]
If $k_i>0$, then $\widehat x_i=T y_{i+1}$ and
$\widehat y_{i+1}=x_i/T$, interchanging the factors in either line.
All factors involving only the intermediate partition are unchanged.
This proves the assertion as a rational identity.
\end{proof}

In Figure~\ref{fig:double} we have $M=3$, $K=4$ and $k=2$.
Removing the fixed row as well would change the distance between the
two lowest active rows.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.38cm,y=-.38cm]
\foreach \offset/\data in {0/{7/10,5/8,2/6,2/2,0/1},14/{8/10,6/7,2/5,2/2,0/1}}{
\begin{scope}[shift={(\offset,0)}]
 \foreach \a/\b [count=\i] in \data {
  \fill[black!16] (0,\i-1) rectangle (\a,\i);
  \draw[thin] (0,\i-1) rectangle (\b,\i);
  \foreach \j in {1,...,\b} {\draw[thin] (\j,\i-1)--(\j,\i);}
  \draw[line width=.8pt] (\a,\i-1)--(\a,\i);
  \pgfmathtruncatemacro{\growth}{\b-\a}
  \node[font=\scriptsize] at (10.75,\i-.5) {$\growth$};
 }
\end{scope}}
\foreach \col/\row in {8/1,6/2}{
 \draw[thick] (\col-.5,\row-.5)--(\col-.5,\row+.5);
 \fill (\col-.5,\row-.5) circle (1.6pt) (\col-.5,\row+.5) circle (1.6pt);
 \fill[black!50] (13+\col+.08,\row-1+.08) rectangle (14+\col-.08,\row-.08);
 \draw[densely dashed] (13+\col,\row) rectangle (14+\col,\row+1);}
\draw[->,thick] (11.55,2.5)--(13.45,2.5);
\node at (5,5.85) {$\lambda/\mu$};
\node at (19,5.85) {$\widehat\lambda/\widehat\mu$};
\end{tikzpicture}
\caption{Removing two forced pairs reduces $(6,5)$ to $(4,3)$.
The dark cells enter $\mu$ and the dashed cells leave $\lambda$.
Numbers give row growths. Row four still contributes to leg lengths.}
\label{fig:double}
\end{figure}

\section{Reflection at a longest row}\label{sec:core-reflection}

Consider a horizontal strip with positive row growths $s_i$.
We keep the endpoints $x_i,y_i=x_i Q^{s_i}$ of the growing rows,
in order from the top, and allow the gaps
\[
 G_{ij}=x_i/y_j\quad(i<j),\qquad G_{i,i+1}=T Z_i
\]
to vary by treating the $Z_i$ as independent variables.  Thus
$G_{ij}=T^{j-i} Q^{\sum_{i<k<j}s_k}\prod_{i\le k<j} Z_k$
in the new numbering.  In a diagram, each $Z_i$ records both the empty
columns between the two strips and the intervening inactive rows.
Choose any row $D$ of largest growth $M$, and put
\[
 X=x_D,\quad Y=y_D=XQ^M,\quad
 K=\sum_{i\ne D}s_i,\quad m=M+K,\quad N=M+2-K .
\]
An index other than $D$ will be called residual.
In this section and the next two we suppress the superscript
$\mathrm{act}$ on $f_\rho$ and $\phi$.

\begin{theorem}[Local positivity]\label{lem:core}
Suppose $K\ge2$, $N\ge0$ and $\rho=(M+1,K-1)$.
The oriented product $B^{\mathrm{act}}$ of \eqref{eq:visible}
is a nonnegative integral sum of terms
\begin{equation}\label{eq:core-count}
 A\prod_{\ell=1}^{r}[A_\ell],
 \qquad r=m+2\sum_{i<j}s_j ,
\end{equation}
where $A,A_\ell$ are ordinary monomials in $Q,T$ and the independent
$Z_i$, and $A_\ell\ne1$.
\end{theorem}

We need the term with second part $K-1$ in a two-letter expansion.
This section reduces its extraction to a cut of size one.
In return, the interval $(X,Y)$ must be
replaced by $(TY,X/T)$, whose endpoint ratio is $1/(T^2Q^M)$.
This reversal is the source of the sign problem.  We will isolate its
contribution in one diagonal entry. Section~\ref{sec:core-center}
eliminates that entry and Section~\ref{sec:core-slots} matches
the remaining denominators to distinct hooks.

\subsection{Cuts and exchange of endpoints}

Put $d=T/Q$ and let $\phi(x,y)=b_m f_{(m)}$ be the one-step
Pieri weight.  By \eqref{eq:phi-product} its factor for rows of
growths $a,b$ with gap $G$ is
\[
 \Phi_{a,b}(G)=
 \frac{(TGQ^a)_b(G/d)_b}{(QGQ^a)_b(G)_b}.
\]
For a two-step cut write $t_i$ for the growth in the second step,
$z_i=y_i Q^{-t_i}$, and $|t|=\sum_i t_i$.  With $0\le t_i\le s_i$,
put $W_t=\phi(x,z)\phi(z,y)/\phi(x,y)$.  Formula \eqref{eq:chain}
in two variables gives
\begin{equation}\label{eq:core-triangular}
 \sum_t W_t v^{|t|}
 =\sum_{0\le j\le m/2}
   \frac{b_{(m-j,j)} f_{(m-j,j)}}{\phi(x,y)}
     v^j P_{(m-2j)}(1,v).
\end{equation}
Indeed multiplication by $e_2$ in two variables adds one cell to
each row with coefficient one by \eqref{eq:vertical}.  Thus
$P_{(a+j,j)}(1,v)=v^jP_{(a)}(1,v)$, where
$P_{(a)}(1,v)=\sum_{h=0}^a b_h b_{a-h}v^h/b_a$ by
the one-row Cauchy identity.  In particular the expansion is triangular,
with diagonal entries one.  Identities obtained on diagrams extend to
independent gaps, since even the grid of all sufficiently large
independent powers of $Q$ is Zariski dense, by induction on the number
of variables.

We use $\mathcal F$ only in shift quotients, with
$\mathcal F(Qw)/\mathcal F(w)=[Tw]/[Qw]$.
Thus $\mathcal F(Q^h w)/\mathcal F(w)=(Tw)_h/(Qw)_h$ for
$h\ge0$, and negative shifts mean reciprocal products.

\begin{lemma}\label{lem:core-cuts}
For each $j$, the coefficient of $v^j$ on the left of
\eqref{eq:core-triangular} is the sum over all $t_i\ge0$ with
$|t|=j$ of
\begin{equation}\label{eq:core-cuts}
 \prod_i b_{t_i}
 \prod_{i,k}\frac{\mathcal F(z_i/x_k)}{\mathcal F(y_i/x_k)}
 \prod_{i<k}
 \frac{\mathcal F(y_i/z_k)\mathcal F(y_k/z_i)}
      {\mathcal F(z_i/z_k)\mathcal F(z_k/z_i)} .
\end{equation}
Before imposing $y_i=x_i Q^{s_i}$ this sum is separately symmetric
in the starts and the ends and has no poles in ratios of ends alone.
On intervals of integral nonnegative lengths, reversing the order
and sending each $(x_i,y_i)$ to $(1/y_i,1/x_i)$ preserves
\eqref{eq:core-triangular}.
\end{lemma}

\begin{proof}
Introduce a second shift quotient
$\mathcal G(Qw)/\mathcal G(w)=[w/d]/[w]$.
The pair factor for a step from $x$ to $y$, with $i<k$, equals
\[
 \frac{\mathcal F(y_i/x_k)}{\mathcal F(y_i/y_k)}
 \frac{\mathcal G(x_i/x_k)}{\mathcal G(x_i/y_k)} .
\]
In the ratio of two steps to one, the four $\mathcal G$ factors
have arguments $x_i/y_k,z_i/z_k$ in the numerator and
$x_i/z_k,z_i/y_k$ in the denominator.  The shift multiplier of
$\mathcal G(w)\mathcal F(1/w)$ is $1/d$.  The total shifts on the
two sides agree, so replacing each $\mathcal G(w)$ by
$1/\mathcal F(1/w)$ leaves this quotient unchanged.  This gives the
off-diagonal factors in \eqref{eq:core-cuts}.  The diagonal ones,
including $b_{t_i}$, are $b_{s_i-t_i}b_{t_i}/b_{s_i}$.  For $t_i>s_i$
the numerator $(Q^{1+s_i-t_i})_{t_i}$ vanishes.  Thus the unrestricted
sum specializes to the required cut for generic starts.  At fixed
total size its two permutation symmetries follow from the formula.

For the pole assertion fix two ends, put $a=t_i$, $b=t_k$,
and write $w=z_i/z_k$.  Their last pair factor is
\[
 \frac{(Tw)_a(T/w)_b}{(Qw)_a(Q/w)_b}.
\]
A pole requires $w=Q^e$, with $-a\le e<0$ or $0<e\le b$.
It is simple at a generic point of the divisor.  Replace $(a,b)$ by
$(a+e,b-e)$.  Both new lengths are nonnegative and the two intermediate
ends exchange at that point.  To compare the coefficients of the poles,
include $b_{t_r}=\mathcal F(y_r/z_r)/\mathcal F(1)$ for $r=i,k$.
The numerator then contains all four $\mathcal F(y_r/z_s)$,
$r,s\in\{i,k\}$, with nonnegative shifts at the collision.
It has the same value after exchange, as do the factors involving
other indices.  The denominator
$\mathcal F(w)\mathcal F(1/w)$ has opposite first-order coefficients
at $w=Q^e u$ and $w=Q^{-e}u$ as functions of $u-1$, since the
second expression is the first with $u$ inverted.
This comparison uses just finite products.  One may divide each
$\mathcal F(Q^r u)$ by $\mathcal F(u)$ and each
$\mathcal F(Q^r/u)$ by $\mathcal F(1/u)$ within the shift quotients.
For $e\ne0$ precisely one denominator factor then has a simple zero
at $u=1$ by the shift rule.  The two principal parts cancel.
The exchange is an involution, proving regularity before any endpoint
specialization.

Finally, interchanging the two lengths gives
\[
 \frac{\Phi_{a,b}(G)}{\Phi_{b,a}(G)}
 =\frac{\mathcal H(GQ^a)}{\mathcal H(GQ^b)},\qquad
 \frac{\mathcal H(Qw)}{\mathcal H(w)}
 =\frac{[Qw][w]}{[Tw][w/d]} .
\]
This follows by completing the two strings of lengths $a,b$ to
length $a+b$.  The arguments $GQ^a,GQ^b$ are the ratios of ends
and of starts, respectively.  Hence the quotients telescope in $W_t$.
Inversion and reversal exchange the steps, taking $|t|$ to $m-|t|$.
The polynomial in \eqref{eq:core-triangular} is palindromic by
symmetry in its two letters.
\end{proof}

\subsection{The reflected projection}

For arbitrary pairs $(x_i,y_i)$ define
\begin{equation}\label{eq:core-trace}
 A(x,y)=\sum_i\frac{y_i-x_i}{d y_i-x_i}
 \prod_{j\ne i}\frac{(y_i-x_j)(d y_i-y_j)}
                       {(y_i-y_j)(d y_i-x_j)} .
\end{equation}
By \eqref{eq:core-cuts} the cut of size one has coefficient $b_1 A$.
Also $(d-1)A$ is the sum of the residues at the $y_i$ of
\begin{equation}\label{eq:core-residue}
 \frac{1}{z}\prod_i
  \frac{(z-x_i)(z-y_i/d)}{(z-y_i)(z-x_i/d)} .
\end{equation}
This proves invariance of $A$ under inversion and reversal even for
arbitrary endpoint ratios.  Indeed the residues at zero and infinity
cancel, and the substitution $z\mapsto 1/(dz)$ in the differential
exchanges the two remaining sets of poles and reverses the sign.
We work throughout in the rational function field, prior to any
specialization such as $Q=T$.

Let $A_R$ be \eqref{eq:core-trace} with row $D$ omitted.
Let $A_*$ be the sum on \emph{all} rows after replacing
$(X,Y)$ by $(TY,X/T)$.
Set
\[
 L=TQ^{M+1},\qquad C=T^2Q^M=dL,\qquad c=C/Q^K=d^2Q^N,
 \qquad \Delta=A_*-\frac{[c]}{c-d}.
\]
At $N=0$ the last fraction is $1+1/d$ by cancellation.
Combine residues before specializing the gaps. For example, a row
immediately below $D$ with $\lambda_{D+1}=\mu_D$ has end $X/T$,
equal to the reflected end. The individual fractions in
\eqref{eq:core-trace} can then be undefined. We keep the gaps
independent until the cancellations in the proof of Theorem~\ref{lem:core}.
For the comparison with the unreflected strip put
\begin{equation}\label{eq:core-normalizer}
 \mathcal U=\prod_{i\ne D}
 \frac{(TY/y_i)_{s_i}(X/(d y_i))_{s_i}}
      {(QY/y_i)_{s_i}(X/y_i)_{s_i}} .
\end{equation}
To check its invariance under inversion and reversal use
\[
 (w)_s=(-w)^sQ^{\binom{s}{2}}(Q^{1-s}/w)_s .
\]
The monomials cancel and the two strings interchange.

\begin{lemma}\label{lem:core-reflection}
Under the hypotheses of Theorem~\ref{lem:core},
\begin{equation}\label{eq:core-reflection}
 \frac{b_M b_K}{b_m}\frac{f_{(M+1,K-1)}}{f_{(m)}}\mathcal U
 =b_1\frac{b_K}{b_{K-1}}\frac{[L]}{[C]}\Delta .
\end{equation}
For the saturated target $(M,K)$, $M\ge K\ge0$, the analogous
left side with $f_{(M,K)}$ equals one.
\end{lemma}

\begin{proof}
Regard both sides as rational functions of $X$ with generic residual
positions.  We first locate the possible poles and evaluate the
saturated coefficient.  At each surviving pole of the first assertion
an exchange of ends will then give exactly that saturated case.

\smallskip
\noindent\emph{Possible poles.}
By triangularity and Lemma~\ref{lem:core-cuts}, the only nonzero
finite poles of the ratio of monic coefficients come from the mixed
factors in \eqref{eq:core-cuts}.  Those involving $X$ require
\[
 y_i/X=Q^u/T\quad\text{or}\quad Y/x_i=Q^u/T,\qquad u\ge1 .
\]
In the first case $u\le t_i\le s_i$.  In the second, $u\le t_D$,
but the pair numerator contains $(Q^{u-s_i+t_i-t_D})_{t_D}$
on this divisor.  For $u>s_i$ its first exponent is at most zero
and its last is nonnegative, so the pole disappears.  Each surviving
pole is simple and canceled by the numerator of $\mathcal U$.
The remaining possibilities are
\begin{equation}\label{eq:core-divisors}
 Q^uY/y_i=1\quad\text{or}\quad X/x_i=Q^u,\qquad 1\le u\le s_i .
\end{equation}
They are pairwise distinct at generic residual positions.  For the
same $i$ the first would give $X/x_i=Q^{s_i-M-u}$, with negative
exponent.

On the first divisor exchange $Y$ and $y_i$ in the normalized
series.  The new lengths are $M+u,s_i-u$.  This substitution is
legitimate in the sum by the pole cancellation in
Lemma~\ref{lem:core-cuts}, and a length zero can be dropped.
A coefficient for a target with first part smaller than $M+u$
vanishes.  Indeed the elementary product $e_{\tau'}$ has leading
monomial symmetric function $m_\tau$ in dominance order, so
$P_\rho$ expands in $e_{\tau'}$ for $\tau\preceq\rho$.
Each such product has at most $\rho_1$ factors and each vertical
Pieri step adds at most one cell to that row.  This holds on a dense grid for
the new lengths and hence identically.  In particular it holds at
the exchanged endpoints, where the remaining mixed denominators are
nonzero for generic parameters. Inversion and reversal take
$Q^uY/y_i=1$ to $X/x_i=Q^u$. Thus none survive for $(M,K)$, and only $u=1$ can survive
for $(M+1,K-1)$.

\smallskip
\noindent\emph{Separation and saturation.}
At $X=\infty$, $\mathcal U$ tends to one, since the two leading
multipliers per shift are $d$ and $1/d$.  In \eqref{eq:core-cuts}
the mixed factor $\mathcal F(z_D/x_i)/\mathcal F(Y/x_i)$ tends to
$d^{-t_D}$ and the pair factor to $d^{t_D}$.  The other mixed factor
tends to one.  Thus the limiting series is the product of
$P_{(M)}(1,v)$ and the residual series.  Inversion and reversal give
finiteness at zero.

For use here and below, the coefficient of $P_{(a+b-j,j)}$ in
$P_{(a)}P_{(b)}$ in two variables is
\begin{equation}\label{eq:core-linearization}
 \ell(a,b,j)=\frac{b_j b_{a-j} b_{b-j}}{b_a b_b}
 \frac{(T^2Q^h)_j}{(TQ^{h+1})_j},\qquad h=a+b-2j ,
\end{equation}
for $0\le j\le\min(a,b)$, and zero otherwise.  Indeed horizontal
Pieri gives $b_{b-j}b_j\Phi_{b-j,j}(TQ^{a-j})/b_b$ in that range,
and the second quotient in $\Phi$ is $b_{a-j}/b_a$.
A residual term of second part $k$ acquires second part
$k+j$ with $j\le K-2k$, by removing the determinant power $k$
before using \eqref{eq:core-linearization}.  Hence only the residual
row can reach $K$.  The saturated left side is constant by the pole
calculation, and its value at infinity is
$b_M b_K\ell(M,K,K)/b_{(M,K)}=1$ by the hook products.

\smallskip
\noindent\emph{Residues at the first shift.}
Let $t=QY/y_i$ and evaluate the coefficient of $(t-1)^{-1}$.
At $t=1$ the exchanged data, denoted by primes, have
$Y'=QY,\ y_i'=y_i/Q,\ M'=M+1,\ K'=K-1$.
They are saturated since $M'\ge K'$.  Thus the residue of the
left side of \eqref{eq:core-reflection} is the value at $t=1$ of
\[
 \frac{b_M b_K}{b_{M+1}b_{K-1}}\,(t-1)\mathcal U/\mathcal U' .
\]
For $j\ne i,D$, division of the strings shifted by one gives
\[
 \frac{(y_i-x_j)(d y_i-y_j)}{(y_i-y_j)(d y_i-x_j)} .
\]
For row $i$, put $s=s_i$.  The first quotient of strings contributes
\[
 \lim_{t\to1}(t-1)
 \frac{(dt)_s(Q^2t)_{s-1}}{(t)_s(dQ^2t)_{s-1}}
 =\frac{[d][T][Q^s]}{[Q][dQ^s]} .
\]
The second contributes
$[1/(dQ^{M+1})]/[Q^{-M-1}]=[TQ^M]/(d[Q^{M+1}])$.
These formulas include $s=1$.  Since
$b_{M+1}/b_M=[TQ^M]/[Q^{M+1}]$, the result is
\[
 b_1\frac{b_K}{b_{K-1}}\frac{[d]}{d}\,A_{R,i},
\]
where $A_{R,i}$ is the $i$th summand of $A_R$.
In $A_*$ that summand acquires the factor
\[
 \frac{(1-dt)(1-t/C)}{(1-t/L)(1-t)} .
\]
Its residue is $[d][C]/(d[L])$, giving the same answer.
The only other possible poles of $A_*$ are the complementary ones
in \eqref{eq:core-divisors} at $u=1$, since a collision of two
ends cancels in the residue sum \eqref{eq:core-residue}.  Reflection
commutes with inversion and reversal, so all principal parts agree.

\smallskip
\noindent\emph{The constant.}
At infinity the reflected row contributes $[C]/(d[L])$ to $A_*$,
and the other terms tend to $A_R$.  On the unreflected side only
$k=0,1$ can reach $K-1$.  Their coefficients in the residual
series are $1$ and $b_1(A_R-[Q^K]/[dQ^K])$, by extracting
the coefficient of $v$ in \eqref{eq:core-triangular}.
For $\rho=(M+1,K-1)$ we have
\[
 b_\rho=b_N b_{K-1}
 \frac{(T^2Q^N)_{K-1}}{(TQ^{N+1})_{K-1}} .
\]
Consequently \eqref{eq:core-linearization} gives
\begin{align*}
 \frac{b_M b_K}{b_\rho}\ell(M,K,K-1)
   &= b_1\frac{[Q^N]}{[dQ^N]},\\
 \frac{b_M b_K}{b_\rho}\ell(M,K-2,K-2)
   &= \frac{b_K}{b_{K-1}}\frac{[L]}{[C]} .
\end{align*}
At $N=0$ the first product is zero by the Pieri range.
The two limiting expressions agree by
\[
 \frac{[Q^N]}{[dQ^N]}
 =\frac{[dQ^K]}{[Q^K]}\frac{[L]}{[C]}
 \left(\frac{[C]}{d[L]}-\frac{[c]}{c-d}
                     +\frac{[Q^K]}{[dQ^K]}\right),
\]
which follows on using $C=dL=cQ^K$ and $c=d^2Q^N$.
This proves \eqref{eq:core-reflection}.
\end{proof}

We record the scalar that converts the reflected projection back to
the integral normalization.  The product
$(-1)^m C_\rho=(T)_N(T)_{K-1}(T^2Q^N)_{K-1}$ ends its last
string at $[C]$.  Since $N+K-2=M$, \eqref{eq:core-reflection}
therefore gives
\begin{equation}\label{eq:core-scalar}
 \frac{(-1)^m C_\rho f_\rho}{\phi(x,y)}
 =\mathcal U^{-1}[L](Q)_M(Q)_{K-1}
 \frac{[T]}{[Q]}
 \frac{(T^2Q^N)_{K-2}}{(TQ^N)_{K-2}}\,\Delta .
\end{equation}

\section{Two triangular recurrences}\label{sec:core-center}

We evaluate $\Delta$ in a form that separates the contribution of
one residual row from that of a pair.  From here through the proof of
Theorem~\ref{lem:core} number the growing rows $1,\ldots,l$ from
\emph{bottom to top}, still writing $D$ for the chosen row.
Reflect its endpoints and multiply all endpoints by $T/X$.
Denote the resulting starts and ends by $X_i,R_i$, so that
\[
 R_i=q_iX_i,\qquad
 q_i=Q^{s_i}\ (i\ne D),\qquad R_D=1,\quad X_D=C,\quad q_D=1/C .
\]
The common rescaling leaves $A_*$ unchanged.  To see the reason for
two arrays, first write $Q=e^\epsilon$, $T=e^{p\epsilon}$ with
$p=1/\alpha>0$, $Z_i=e^{\epsilon v_i}$, and $X_i=e^{\epsilon x_i^0}$,
$R_i=e^{\epsilon r_i^0}$.  Set $\delta=p-1$,
$\ell_i^0=x_i^0-\delta$ and $s_i^0=r_i^0-x_i^0$.
In these additive coordinates $s_D^0=-M-2p$ and
$\ell_D^0-r_D^0=M+p+1$.  The two recurrences will have the limits
\begin{align*}
 (r_j^0-\ell_i^0)F^0_{ij}
 &=1-\sum_{k<i}s_k^0F^0_{kj}-\sum_{k>j}s_k^0F^0_{ik},
       &&i\le j,\\
 (\ell_j^0-r_i^0)U^0_{ij}
 &=1+\sum_{k<i}s_k^0U^0_{kj}+\sum_{k>j}s_k^0U^0_{ik},
       &&i<j\ \text{or }i=j=D .
\end{align*}
The two denominators are the two distances between opposite ends of
the intervals.  On the special diagonal the first distance has the
wrong sign.  The second is positive and supplies the extra identity
\[
 (M+p+1)U^0_{DD}=1+\sum_{i\ne D}s_i U^0_{iD},
\]
where we read the subscripts symmetrically.  It is this identity
that lets us eliminate $F^0_{DD}$.  We give the argument directly
in multiplicative coordinates.

\subsection{A residue calculation}

Set
\[
 L_i=X_i/d,\quad a_i=R_i-X_i,\quad \beta_i=a_i/d,\quad
 m_i=\prod_{k<i}q_k,\quad \sigma_i=R_i m_i,\quad \omega_i=1/\sigma_i .
\]
Define $F_{ij}$ and $U_{ij}$, with the same index ranges as above, by
\begin{equation}\label{eq:core-arrays}
\begin{aligned}
 (R_j-L_i)F_{ij}&=1-\sum_{k<i}\beta_k F_{kj}-\sum_{k>j}a_k F_{ik},\\
 (L_j-R_i)U_{ij}&=\omega_i+\sum_{k<i}a_k U_{kj}
                           +\sum_{k>j}\beta_k U_{ik}.
\end{aligned}
\end{equation}
Each right side uses only strictly larger intervals.
Multiplying $F,U$ by $\epsilon$ and taking leading terms gives
$F^0,U^0$ above.  The next identity holds for arbitrary generic
endpoints.  The special entry $U_{DD}$ will be used only afterwards.

\begin{lemma}\label{lem:core-transport}
For $i<j$ put
\[
 P_{ij}=R_i(F_{ii}-F_{ij})+X_j(F_{jj}-F_{ij})
             +\sum_{i<k<j}a_k(F_{ik}-F_{kj}).
\]
Then
\begin{equation}\label{eq:core-transport}
 A_*=\sum_i\beta_iR_i\omega_i F_{ii}
       +\sum_{i<j}\beta_i\beta_j
           \bigl(d\omega_i F_{ij}+U_{ij}P_{ij}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
In \eqref{eq:core-residue}, separate the factors with poles at
$R_i$ from those with poles at $L_j$.  Let $S_{ij}$ be the sum of
the residues at all $R$'s of
\[
 \frac1z\prod_{k\le i}\left(1+\frac{a_k}{z-R_k}\right)
 \prod_{k\ge j}\left(1-\frac{\beta_k}{z-L_k}\right).
\]
Thus $S_{0j}=0$, $S_{l1}=(d-1)A_*$, and
$S_{i,l+1}=1-1/m_{i+1}$ by taking the other residues at zero
and infinity.

Process the square array in increasing row and decreasing column
order.  At $(i,j)$ let the incoming horizontal and vertical values be
\[
 u_i=\frac{S_{i,j+1}-S_{i-1,j+1}}{a_i},\qquad
 v_j=\frac{S_{i-1,j+1}-S_{i-1,j}}{\beta_j}.
\]
The outgoing values use column $j$ in place of $j+1$ in the first
difference and row $i$ in place of $i-1$ in the second.  Subtracting
the four residues and using
\[
 \frac{R_i-L_j}{(z-R_i)(z-L_j)}
 =\frac1{z-R_i}-\frac1{z-L_j}
\]
gives
\begin{equation}\label{eq:core-cell}
 u_i'=u_i-\frac{\beta_j}{R_i-L_j}(u_i-v_j),\qquad
 v_j'=v_j+\frac{a_i}{R_i-L_j}(u_i-v_j).
\end{equation}
The incoming boundary values are $\omega_i,0$, since
$1/m_i-1/m_{i+1}=a_i\omega_i$.  The final horizontal values
weighted by $a_i$ sum to $S_{l1}$.

For $i<j$ write $w_j=-v_j$.  The updates are
\[
 U_{ij}=\frac{u_i+w_j}{L_j-R_i},\qquad
 u_i'=u_i+\beta_jU_{ij},\qquad w_j'=w_j+a_iU_{ij},
\]
as accumulated updates give exactly \eqref{eq:core-arrays}.
On the other side of the diagonal we compute the linear functional
giving $S_{l1}$ by going backwards.  The matrix in \eqref{eq:core-cell}
is self-adjoint for the bilinear form with matrix
$\operatorname{diag}(a_i,\beta_j)$, since its weighted off-diagonal
entries agree.  Start at the output with horizontal and vertical
values $1,0$.  At the transposed cell $(j,i)$, the incoming values
$\alpha_j,\eta_i$ in the reverse order give
\[
 F_{ij}=\frac{\alpha_j-\eta_i}{R_j-L_i},\qquad
 \alpha'_j=\alpha_j-\beta_i F_{ij},\qquad
 \eta'_i=\eta_i+a_j F_{ij}.
\]
This is the first recurrence in \eqref{eq:core-arrays}, including
the formula for $F_{ii}$ when the two computations reach the diagonal.

The two updates for $(i,j)$ and $(j,i)$ can be performed together
in decreasing order of $j-i$.  Track the scalar
\[
 \mathcal B=\sum_i(a_i u_i\eta_i-\beta_i w_i\alpha_i),
\]
initially zero.  The change comes from the terms of indices $i,j$.
After division by $\beta_i\beta_j F_{ij}$ it is
\[
 d^2u_i+w_j+(R_i-d X_j)\frac{u_i+w_j}{L_j-R_i}
 =(1-d^2)\frac{R_i u_i+L_j w_j}{L_j-R_i}.
\]
On the diagonal apply \eqref{eq:core-cell} with $v_i=-w_i$.
The desired functional there is
$\sum_i(a_i\alpha_i u'_i+\beta_i\eta_i v'_i)$.
Subtracting the final $\mathcal B$ from it leaves
\[
 (d-1)\sum_i\beta_i F_{ii}(R_i u_i+L_i w_i),
\]
by $R_i-L_i-\beta_i=(1-1/d)R_i$ and
$R_i-L_i-a_i=(d-1)L_i$.

Add the changes of $\mathcal B$ back and divide by $d-1$.
At a cell $(i,j)$, including the diagonal, we have
\[
 u_i=\omega_i+\sum_{k>j}\beta_k U_{ik},\qquad
 w_j=\sum_{k<i}a_k U_{kj}.
\]
Thus the diagonal contributes the first sum in
\eqref{eq:core-transport} and the terms
$\beta_i\beta_j U_{ij}(R_i F_{ii}+X_j F_{jj})$ for $i<j$.
For the other cells use
\[
 (R_i+X_j)U_{ij}-(d+1)\frac{R_i u_i+L_j w_j}{L_j-R_i}
 =d u_i-w_j.
\]
The constant part of $d u_i-w_j$ gives $d\omega_i$.
For each $i<k<j$ the cells $(i,k)$ and $(k,j)$ contribute
$\beta_i\beta_j a_k(F_{ik}-F_{kj})$ to the coefficient of $U_{ij}$.
This yields precisely $P_{ij}$ and proves the identity.
\end{proof}

\subsection{Eliminating the reversed row}

We shall subtract the value of the second array at $(D,D)$
and its differences along row and column $D$. This removes every
pair involving $D$. Two identities for the remaining sums will also
eliminate $F_{DD}$. Write
\[
 \tau_i=1/m_i,\qquad \xi_i=\tau_i-\tau_{i+1}=a_i/\sigma_i,
 \qquad \sum_i\xi_i=1-c,
\]
where $\tau_1=1$ and $\tau_{l+1}=c$.  On the respective triangles put
\[
 \Theta_{ij}=X_iF_{ij}-\sum_{k<i}a_kF_{kj},\qquad
 W_{ij}=\sigma_i\sigma_j U_{ij},\qquad \Theta_i=\Theta_{ii}.
\]
For $i<j$ and for single indices define
\begin{align*}
 H_{ij}&=(\Theta_i-\Theta_{ij})/d+\Theta_j-\Theta_{ij},\\
 \Gamma_i&=
 \begin{cases}
  W_{DD}-W_{iD},& i<D,\\
  0,&i=D,\\
  (W_{DD}-W_{Di})/d,&i>D,
 \end{cases}\\
 V_{ij}&=W_{ij}-W_{DD}+\Gamma_i+d\Gamma_j .
\end{align*}
In particular $V_{iD}=V_{Dj}=0$ whenever defined.

\begin{lemma}\label{lem:core-centered}
With the sums restricted to residual indices,
\begin{equation}\label{eq:core-centered}
 d^2\Delta=\sum_{i<j}\xi_i\xi_j H_{ij} V_{ij}
  +(c/d-d)\sum_i\xi_i\Gamma_i
                        \left(\Theta_i+\frac{dc}{c-d}\right).
\end{equation}
At $N=0$ the second sum is omitted.  This identity uses only the
endpoint data and $\tau_{l+1}=c$, so it still holds if some of the
residual rows have been removed and the endpoints adjusted to keep
this value of $c$.
\end{lemma}

\begin{proof}
Until the last step include $D$ in all sums.  The first recurrence
in \eqref{eq:core-arrays} says that
\begin{equation}\label{eq:core-theta}
 R_j F_{ij}+\sum_{k>j}a_k F_{ik}=1+\Theta_{ij}/d .
\end{equation}
Use this for $(\Theta_i-\Theta_{ij})/d$ and the definition for
$\Theta_j-\Theta_{ij}$.  The end terms give
$R_i(F_{ii}-F_{ij})+X_j(F_{jj}-F_{ij})$, with the intermediate
terms $\sum_{i<k<j}a_k(F_{ik}-F_{kj})$.  Thus $H_{ij}=P_{ij}$.
Applying \eqref{eq:core-theta} on the diagonal to collect the terms
linear in $F$ in \eqref{eq:core-transport}, we obtain
\begin{equation}\label{eq:core-uncentered}
 d^2 A_*=d(1-c)+P+\sum_{i<j}\xi_i\xi_j W_{ij}H_{ij},
 \qquad P=\sum_i\xi_i\Theta_i .
\end{equation}

We need the sums of $H_{ij}$ with one and with both indices free.
First,
\begin{align*}
 \sum_{j>i}\xi_j(1+\Theta_{ij}/d)&=\tau_{i+1}\sum_{k>i}a_k F_{ik},\\
 \sum_{j<i}\xi_j\Theta_{ji}&=\tau_i\sum_{k<i}a_k F_{ki}.
\end{align*}
Indeed the coefficients on the left after expansion are
$\xi_k R_k+a_k\sum_{i<j<k}\xi_j=a_k\tau_{i+1}$ and
$\xi_k X_k-a_k\sum_{k<j<i}\xi_j=a_k\tau_i$, respectively.
Since $R_i\tau_{i+1}=X_i\tau_i$, adding the equations and using
\eqref{eq:core-theta} and the definition of $\Theta_i$ gives
\[
 \sum_{j>i}\xi_j\Theta_{ij}+d\sum_{j<i}\xi_j\Theta_{ji}
      =dc+(\tau_{i+1}-d\tau_i)\Theta_i .
\]
Substitute this in the first sum below, then multiply by $\xi_i$
and sum over $i$.  Each unordered pair then occurs with weight
$1+d$.  The two identities are
\begin{equation}\label{eq:core-contractions}
\begin{aligned}
 \sum_{j>i}\xi_j H_{ij}+d\sum_{j<i}\xi_j H_{ji}
   &= P-(d+1)c+(d-c/d)\Theta_i,\\
 \sum_{i<j}\xi_i\xi_j H_{ij}
   &=(1-c/d)P-c(1-c).
\end{aligned}
\end{equation}

The extra diagonal equation for $U$ in \eqref{eq:core-arrays},
multiplied by $d\sigma_D$, reads
\[
 (\tau_{D+1}-d\tau_D)W_{DD}
 =d+d\sum_{i<D}\xi_i W_{iD}+\sum_{j>D}\xi_j W_{Dj}.
\]
Equivalently
\begin{equation}\label{eq:core-gamma}
 \sum_i\xi_i\Gamma_i=1+(1-c/d)W_{DD}.
\end{equation}
Insert $W_{ij}=V_{ij}+W_{DD}-\Gamma_i-d\Gamma_j$ in
\eqref{eq:core-uncentered}.  By \eqref{eq:core-contractions} the
coefficient of $P$ is $1+(1-c/d)W_{DD}-\sum_i\xi_i\Gamma_i$,
which vanishes.  The constant terms and those in $\Theta_i$ give
\[
 d^2 A_*=d+c+(d-c/d)\left(cW_{DD}-\sum_i\xi_i\Gamma_i\Theta_i\right)
                    +\sum_{i<j}\xi_i\xi_j H_{ij}V_{ij}.
\]
Subtract $d^2[c]/(c-d)$ and use
$d+c-d^2[c]/(c-d)=dc(d-c/d)/(d-c)$ together with
\eqref{eq:core-gamma}.  This yields \eqref{eq:core-centered} since
the terms involving $D$ vanish.  For $N=0$ we have $c=d^2$,
so $c/d-d=0$ identically.
\end{proof}

In the additive limit with $b=N+\delta$ the right side of
\eqref{eq:core-centered} becomes
\begin{align*}
 &\sum_{i<j}s_i s_j(F^0_{ii}+F^0_{jj}-2F^0_{ij})
   (U^0_{DD}-U^0_{iD}-U^0_{jD}+U^0_{ij})\\
 &\hspace{15mm}{}+N\sum_i s_i(U^0_{DD}-U^0_{iD})(F^0_{ii}+1/b).
\end{align*}
Indeed $\xi_i/\epsilon\to s_i$ on residual rows,
$\epsilon\Theta_{ij}\to F^0_{ij}$,
$\epsilon W_{ij}\to U^0_{ij}$ and $(c/d-d)/\epsilon\to N$.
For $N=0$ we again omit the second sum.  The two differences in
the pair term explain the next step.  One selects intervals
separating $i$ and $j$, the other those separating the pair from $D$.

\section{Interval differences and the original hooks}\label{sec:core-slots}

For an array $Y$ on either of the triangles in \eqref{eq:core-arrays}
write
\[
 (\partial Y)_{ij}=Y_{ij}-Y_{i-1,j}-Y_{i,j+1}+Y_{i-1,j+1}
\]
with zero outer boundary.  Then $Y_{ij}$ is the sum of
$(\partial Y)_{ab}$ over all intervals $[a,b]$ containing $[i,j]$.
This also holds at $DD$ for the second array.  Write
\[
 h=\partial F,\qquad \eta=\partial\Theta,\qquad u=\partial W.
\]
In the following factor counts we count a binomial $[A]$ with
multiplicity $+1$ in a numerator and $-1$ in a denominator.  Here
$A$ is an ordinary nonconstant monomial in the parameters and gaps.
A Laurent monomial outside the brackets contributes zero.

\subsection{Recurrences preserving the factor count}

Put $D_{ij}=R_j-L_i$, $g_{ij}=L_j-R_i$ in their respective triangles
and let $e_{ij}$ be one at $(1,l)$ and zero elsewhere.  Terms involving
a nonexistent neighbor are always omitted.  Taking the mixed difference
in the first equation of \eqref{eq:core-arrays} gives
\begin{equation}\label{eq:core-h}
 D_{ij}h_{ij}=e_{ij}
  +\frac{X_i-R_{i-1}}d\sum_{a<i}h_{aj}
  +(X_{j+1}-R_j)\sum_{b>j}h_{ib}.
\end{equation}
The two boundary coefficients are $L_i-L_{i-1}-\beta_{i-1}$
and $R_{j+1}-R_j-a_{j+1}$, respectively.
The definition of $\Theta$ gives
$\eta_{ij}=X_i h_{ij}+(X_i-R_{i-1})\sum_{a<i}h_{aj}$.
To keep a common factor count, combine these terms before expanding.
Since $X_i/d+D_{ij}=R_j$, we get
\begin{equation}\label{eq:core-eta}
 D_{ij}\eta_{ij}=X_i e_{ij}
    +R_j(X_i-R_{i-1})\sum_{a<i}h_{aj}
    +X_i(X_{j+1}-R_j)\sum_{b>j}h_{ib}.
\end{equation}

For the other triangle first put $W'_{ij}=\sigma_iU_{ij}$ and
$\varphi=\partial W'$.  The recurrence becomes
\[
 g_{ij} W'_{ij}
 =1+\sigma_i\sum_{k<i}\xi_k W'_{kj}
                   +\sum_{k>j}\beta_k W'_{ik}.
\]
Hence
\begin{equation}\label{eq:core-varphi}
 g_{ij}\varphi_{ij}=e_{ij}
  +(\sigma_i-\sigma_{i-1})\sum_{a<i}\tau_a\varphi_{aj}
  +\frac{R_{j+1}-X_j}d\sum_{b>j}\varphi_{ib}.
\end{equation}
Indeed the coefficient of $\varphi_{aj}$ in the mixed difference,
after moving the boundary terms to the right, is
\[
 R_i-R_{i-1}+\sigma_i\xi_{i-1}
   +(\sigma_i-\sigma_{i-1})\sum_{a\le k<i-1}\xi_k
 =(\sigma_i-\sigma_{i-1})\tau_a
\]
by $R_i=\sigma_i\tau_i$.  The right boundary gives
$L_{j+1}-L_j+\beta_{j+1}$.

Since $W_{ij}=\sigma_j W'_{ij}$, we have
\[
 u_{ij}=\sigma_j\varphi_{ij}
              -(\sigma_{j+1}-\sigma_j)\sum_{b>j}\varphi_{ib},
 \qquad \sum_{b>j}u_{ib}=\sigma_{j+1}\sum_{b>j}\varphi_{ib}.
\]
Set $\varepsilon_j=1-\sigma_j/\sigma_{j+1}$ for $j<l$ and zero
for $j=l$.  The identity $\sigma_{j+1}/\sigma_j=R_{j+1}/X_j$
gives $\sigma_j(R_{j+1}-X_j)/d=(\sigma_{j+1}-\sigma_j)L_j$.
Thus \eqref{eq:core-varphi} gives
\begin{equation}\label{eq:core-u}
 g_{ij}u_{ij}=\sigma_l e_{ij}
   +(\sigma_i-\sigma_{i-1})\sum_{a<i}\tau_a\sigma_j\varphi_{aj}
   +\varepsilon_j R_i\sum_{b>j}u_{ib}.
\end{equation}
Keeping $\varphi$ in the middle term ensures that a step to a larger
interval adds just one numerator binomial.  All these calculations
include $i=j=D$ for $W$.

\begin{lemma}\label{lem:core-slots}
Here $i<j$ means that $i$ is the lower row and $j$ the upper.
Each pair term of \eqref{eq:core-centered} expands using one path in
\eqref{eq:core-eta}, \eqref{eq:core-h} and one in
\eqref{eq:core-u}, \eqref{eq:core-varphi}.  A singleton term uses
the second path and either a first path or the scalar $dc/(c-d)$.
After removing Laurent monomials, the possible denominator factors
are
\begin{equation}\label{eq:core-slots}
 [R_j/L_i]\ (i\le j,\ (i,j)\ne(D,D)),\qquad
 [L_j/R_i]\ (i<j\text{ or }i=j=D),
\end{equation}
and $[TQ^{N-1}]$ for the scalar when $N\ge1$.
No summand uses a position more than once.  All binomials have
ordinary nonconstant monomial arguments, all multipliers are Laurent
monomials with positive integral coefficients, and each summand of
$\Delta$ has net count zero.
\end{lemma}

\begin{proof}
First consider the linear combinations in \eqref{eq:core-centered}.
By telescoping, $H_{ij}$ sums $\eta_{ab}$ over intervals $[a,b]$
containing just one of $i,j$, with weight $1/d$ for $i$ and $1$
for $j$.  Also $\Theta_i$ sums the increments over intervals
containing $i$.  Thus no first path uses the interval $[D,D]$.

The difference $\Gamma_i$ sums $u_{ab}$ over intervals containing
$D$ but missing $i$, with weight one for $i<D$ and $1/d$ for
$i>D$.  In $V_{ij}$ an interval containing both $i,j$ but missing
$D$ has weight one.  An interval containing $D$ but missing both
$i,j$ has weight
\[
 \begin{cases}
 d,&i<j<D,\\
 1/d,&D<i<j,\\
 1,&i<D<j .
 \end{cases}
\]
All other weights vanish.  For instance, when $i<j<D$, an interval
containing $i,D$ must contain $j$, and one containing $j,D$ but
missing $i$ contributes $-1+1$ from $-W_{DD}+\Gamma_i$.
When $D<i<j$ the corresponding cancellation is
$-1+d(1/d)$.  When $i<D<j$, missing just one end gives the same
cancellations.

In each of the four recurrences a path followed backwards strictly
enlarges its current interval until it reaches $[1,l]$.  Its denominators
are $D_{ij}$ on the first triangle, $g_{ij}$ on the second.  Removing
$L_i$ or $R_i$ gives \eqref{eq:core-slots}.  The numerator differences
at each step are monomials times a single bracket with argument
\[
 X_{i+1}/R_i\qquad\text{or}\qquad
 R_{i+1}/X_i=\sigma_{i+1}/\sigma_i
\]
at the relevant boundary.  This includes
$\varepsilon_i=(\sigma_i/\sigma_{i+1})[\sigma_{i+1}/\sigma_i]$.
Write $TZ$ for the original gap at that boundary.
Away from $D$ the two arguments are $TZ$ and $q_iq_{i+1}TZ$.
At either boundary of $D$ they are $CZ$ and $q_k Z$, with $k$
the neighboring residual row.  They are ordinary nonconstant
monomials, even for a touching pair with $Z=1$.

For the denominators let $i<j$ in the present bottom-to-top order
and let $G$ be the original upper start divided by the lower end.
The following table gives both arguments, using $s$ for the width
of the residual member of a pair meeting $D$.
\begin{equation}\label{eq:core-pairslots}
\begin{array}{lll}
 \toprule
 \text{pair}&R_j/L_i&L_j/R_i\\
 \midrule
 i,j\ne D & TGQ^{s_i+s_j-1}&G/d\\
 i=D\text{ or }j=D&GQ^{s-1}&GQ^{M+1}\\
 \bottomrule
\end{array}
\end{equation}
For example, if $j=D$ then $R_i=T/G$, whereas if $i=D$ then
$X_j=TQ^M G$.  Substitution gives the same second line.
The diagonals used in the two arrays have arguments $TQ^{s_i-1}$
for $i\ne D$ and $L$ for $DD$, respectively.  All these arguments
are ordinary since $G$ is divisible by $T$.

Each step therefore adds one denominator and one numerator,
except at $[1,l]$, where only the denominator occurs.  Every path
has count $-1$.  On the residual rows
$\xi_i=(X_i/\sigma_i)[q_i]$, of count one.  For $N\ge1$ the
remaining factors satisfy
\[
 c/d-d=d[Q^N],\qquad c-d=d[TQ^{N-1}].
\]
Thus $dc/(c-d)$ also has count $-1$, and both kinds of terms in
\eqref{eq:core-centered} have net count zero.  For $N=0$ only the
pair terms occur.  The proof uses $d$ and $1/d$ as Laurent monomials
throughout.
\end{proof}

\subsection{Allocation of the hooks}

\begin{proof}[Proof of Theorem~\ref{lem:core}]
Multiply \eqref{eq:core-scalar} by the visible product of hooks above
the growing cells times $\phi$.  For an upper row $j$ and a lower
row $i$ of widths $a=s_j,b=s_i$, respectively, the old lower hooks
and final upper hooks are $(G)_b$ and $(Q^{a+1}G)_b$,
where $G=x_j/y_i$.  At the $t$th new column of the lower row,
counted from the left, their arguments are $G Q^{b-t}$ and
$G Q^{a+b+1-t}$.  These cancel the denominators of
$\Phi_{a,b}(G)$, leaving
\begin{equation}\label{eq:core-psi}
 \Psi=\prod_i\frac{(T)_{s_i}}{(Q)_{s_i}}
        \prod_{i<j}(TGQ^{s_j})_{s_i}(G/d)_{s_i},
 \qquad G=x_j/y_i\text{ in each pair}.
\end{equation}
Thus $B^{\mathrm{act}}$ is $\Psi$ times the right side of
\eqref{eq:core-scalar}.  If one keeps an inactive upper row, the
same calculation with $a=0$ contributes two ordinary strings.
In the normalized cuts its factors telescope since
$\Phi_{0,b-b'}(GQ^{b'})\Phi_{0,b'}(G)=\Phi_{0,b}(G)$.
An inactive lower row contributes no factor.

For two residual rows the last factor of the first string and the
first factor of the second in \eqref{eq:core-psi} give the first
line of \eqref{eq:core-pairslots}.  For a pair meeting $D$, the
corresponding factor of $\mathcal U^{-1}$ is
\begin{equation}\label{eq:core-cross}
 \frac{(G)_s(GQ^{M+1})_s}{(G/d)_s(GTQ^M)_s}.
\end{equation}
When $D$ is above, this is immediate from \eqref{eq:core-normalizer}.
When $D$ is below, $x_j/Y=G$ for the upper member $j$, so that
$Y/y_j=1/(GQ^s)$ and $X/y_j=1/(GQ^{M+s})$.  Reverse both
strings as in \eqref{eq:core-normalizer} to obtain
\eqref{eq:core-cross} with no monomial left over.
For $D$ above, its denominator consumes both full strings in
\eqref{eq:core-psi}.  For $D$ below, the two strings start at
$TGQ^s$ and $G/d$ and have length $M$.  The last $s$ factors of the
first and first $s$ of the second give the required denominator,
since $s\le M$.  This includes a tie for the maximum.
The last and first factors, respectively, of the two numerator
strings of \eqref{eq:core-cross} give the second line of
\eqref{eq:core-pairslots}.

The residual diagonal $[TQ^{s_i-1}]$ is the last factor of
$(T)_{s_i}$ in \eqref{eq:core-psi}.  The extra diagonal at $D$
uses the single $[L]$ in \eqref{eq:core-scalar}.  The factor $(Q)_M$
there cancels the distinguished factorial denominator.  The remaining
$(T)_M$ contains $(TQ^N)_{K-2}$ as its final string, leaving $(T)_N$.
For $N\ge1$ its last factor supplies $[TQ^{N-1}]$ when needed,
including $[T]$ at $N=1$.  No such division occurs for $N=0$.
Both strings of length $K-2$ are empty at $K=2$.
These assignments are disjoint by lower row, upper row and hook type,
even when distinct hooks give identical binomials.  In particular
$(T^2Q^N)_{K-2}$ remains unused.

It remains to cancel the ordinary factorial denominators of the
residual rows.  In a pair term let $I=\{i,j\}$ be its two chosen
rows, and in a singleton term put $I=\{i\}$.  Each $\xi_i$ for
$i\in I$ removes $[Q^{s_i}]$ from its own factorial.  Write
$t_i=s_i-\mathbf1_{\{i\in I\}}$ for the new residual lengths.
Including the $[Q^N]$ of the singleton term, what remains is
\[
 \frac{(Q)_{K-|I|}}{\prod_{i\ne D}(Q)_{t_i}}\,
 \begin{cases}
 [Q^{K-1}]/[Q],& |I|=2,\\
 [Q^N]/[Q],& |I|=1 .
 \end{cases}
\]
The Gaussian multinomial has nonnegative integral coefficients
by the Gaussian binomial recursion, and the second factor is a
geometric sum.  This includes the case of only one residual row.

We have obtained a sum as in \eqref{eq:core-count} with possibly
Laurent prefactors $A$.  Indeed $\Psi$ has net count twice the sum
of the lower widths over all pairs.  The two factorials and $[L]$
in \eqref{eq:core-scalar} contribute $M+K$ together.  All other
quotients and each term of $\Delta$ have count zero, and the
Gaussian and geometric sums replaced equal numbers of numerator
and denominator factors.

Finally the original active product is regular at the simultaneous
origin of $Q,T$ and all $Z_i$.  To see this, use the unreflected
cuts of \eqref{eq:core-triangular}.  For a pair $i<j$ in bottom-to-top
order the two gaps are $GQ^{t_i}$ and $GQ^{s_j-t_j}$, where here
$t$ denotes the second-step growths.  Since $T$ divides $G$, even
$G/d$ is an ordinary monomial divisible by $Q$.  Thus every Pieri
factor in the original cuts is a unit at the origin, as are the $b$
ratios.  Triangular extraction uses only these units and addition
and subtraction.  The visible hooks are regular too.

If some Laurent prefactor had a negative exponent, we could choose
strictly positive integer weights on all variables giving it negative
weighted degree.  Substitute a common indeterminate raised to these
weights.  Each bracket has constant term $-1$, and the terms of
least degree have the same sign $(-1)^r$ since the count $r$ is fixed.
They cannot cancel, contradicting regularity at the origin.
All prefactors are therefore ordinary monomials, proving the lemma.
\end{proof}

\section{Cutting a diagram by column depth}\label{sec:depth}

A cell has depth $d$ if it is the $d$th new cell from the top of its
column. Set
\[
 V_d=\#\{c:\lambda'_c-\mu'_c\ge d\},\qquad
 A_i^d=\min(\lambda_i,\mu_{i-d}),\quad \mu_j=\infty\ (j\le0).
\]
Thus $A^0=\mu$, and $A^d/A^{d-1}$ consists of the $V_d$ cells at depth $d$.

\begin{theorem}\label{thm:depth}
If a prefix sum of $\nu$ exceeds that of $V$, then $f_\nu=0$.
Suppose $\nu\preceq V$ and the lists, padded by zeros, admit a division
into consecutive groups of one or two entries with equality of prefix
sums at the end of each group. For each pair $(d,d+1)$ form
\[
 \sigma_i=\max(A_i^{d-1},A_{i+1}^{d+1}),\quad
 \tau_i=A_i^d,\quad
 \rho=(\nu_d-V_{d+1},\nu_{d+1}-V_{d+1}).
\]
The strip $\tau/\sigma$ consists of the bottom cells of the columns of
height exactly $d$. Suppose for every pair that $\rho$ is empty, a row,
or has the form $(M+1,K-1)$ of Theorem~\ref{lem:core} for this strip.
Then \eqref{eq:strong} holds.
\end{theorem}

\begin{proof}
After $j$ letters in \eqref{eq:chain} the total number of cells added is
at most $\sum_{i\le j}V_i$, with equality only at $A^j$.
If the bound failed for some nonzero coefficient on the left, take the
largest offending prefix sum. Lemma~\ref{lem:top} and independence in the
two alphabets preclude cancellation in that degree. At equality the same
lemma identifies $b_\nu f_\nu$ with the product of the coefficients in
the two smaller chain polynomials. Iterate this argument at the chosen cuts.

Write $\mathcal P=\prod_j\phi_{A^j/A^{j-1}}$ for the weight of the chain
assigning each cell its depth. A singleton contributes precisely its factor
in $\mathcal P$. In a pair, Lemma~\ref{lem:doubles} applied to
$A^{d+1}/A^{d-1}$ removes $V_{d+1}$ double columns, leaving the stated
strip. Since $P_{(r+k,s+k)}(u,v)=(uv)^kP_{(r,s)}(u,v)$, the remaining
partition is $\rho$. Its second part is nonnegative by the prefix bound.
Compare at the reference chain, where every remaining cell enters in
the first step. The scalar in Lemma~\ref{lem:doubles} and the factors of
the inactive rows cancel, giving
\begin{equation}\label{eq:depth-chain}
 b_\nu f_\nu=\mathcal P\prod_d
       \frac{b_\rho f_\rho^{\rm act}(\sigma,\tau)}
            {\phi^{\rm act}(\sigma,\tau)} .
\end{equation}
Here and below $d$ in products runs over starts of pairs and the local
letters $\sigma,\tau,\rho$ depend on $d$. The denominator is a nonzero
Pieri weight, even when the desired coefficient vanishes.

\subsection*{Which hooks remain}
For each growing column $c$ let $a=\mu'_c+1$, $b=\lambda'_c$ and
$h=b-a+1$. Set
\[
 U=\prod_c\left(\prod_{i<a}L_\mu(i,c)\right)
             \left(\prod_{i<b}U_\lambda(i,c)\right),
 \qquad W=U\mathcal P .
\]
Let $W_d$ be $\phi^{\rm act}(\sigma,\tau)$ times the pairs of hooks
in \eqref{eq:visible}. Equations \eqref{eq:integral} and
\eqref{eq:depth-chain} give
\begin{equation}\label{eq:depth-hooks}
 G_{\mu\nu}^{\lambda}
 =\frac{C_\mu C'_\lambda}{U}\,
  \frac{C'_\nu}{\prod_d C'_\rho}\,
  \frac{W}{\prod_d W_d}\,
  \prod_d(-1)^{|\rho|}B^{\rm act}(\sigma,\tau;\rho).
\end{equation}
The first quotient consists of unused hooks. For $C'_\rho$ take the
hooks of $\nu$ in rows $d,d+1$ to the right of column $V_{d+1}$.
Their legs agree since $\nu_{d+2}\le V_{d+2}\le V_{d+1}$ by the
next prefix bound.

The column $c$ grows in each of the first $h$ steps, so \eqref{eq:phi}
telescopes. Its contribution to $W$ is
\begin{equation}\label{eq:depth-column}
 W(c)=\prod_{i<a}U_\mu(i,c)\prod_{i<b}U_\lambda(i,c)
       \prod_{i\le b}\frac{L_{A^h}(i,c)}{U_{A^h}(i,c)} .
\end{equation}
For $i<b$, cancel the denominator against $U_\lambda(i,c)$ if
$\lambda_i\le\mu_{i-h}$, otherwise against $U_\mu(i-h,c)$.
In the latter case $1\le i-h<a$ and $b-i=(a-1)-(i-h)$, so both
the arm and the leg agree. Distinct denominators use distinct cells.

Only if $h=d$ starts a pair do we also have to divide by
\[
 W_d(c)=\frac{L_{A^d}(b,c)}{U_{A^d}(b,c)}
        \prod_{\substack{i<b\\i\ {\rm active\ in}\ \tau/\sigma}}
            U_\sigma(i,c)L_{A^d}(i,c).
\]
The bottom ratio and all lower hooks displayed here occur in
\eqref{eq:depth-column}. For an active $i<b$,
$A_i^d>\max(A_i^{d-1},A_{i+1}^{d+1})$ implies
$\sigma_i=\max(\mu_{i-d+1},\lambda_{i+1})$ and $i\ge d$.
Since $\sigma'_c=b-1$, the hook $U_\sigma(i,c)$ is the unused one
of $U_\mu(i-d+1,c)$ and $U_\lambda(i+1,c)$ in the cancellation at $i+1$.
For $i+1=b$ the latter hook lies outside \eqref{eq:depth-column}.
We account for it together with all bottom denominators.

\subsection*{The bottom row of a column}
Fix $b$. The growing columns ending in this row form an interval ending
at $\lambda_b$. Their heights increase weakly to the right.
Let $m_h$ count those of height $h$, $s=\sum_h m_h$ and
$F_j=\prod_{v=1}^j(1-Q^v)$. Each nonempty group ends at $A_b^h$.
Thus the bottom hooks from the first fraction of \eqref{eq:depth-hooks}
and the bottom denominators of \eqref{eq:depth-column} give
\[
                        F_s/\prod_h F_{m_h}.
\]
For each pair start $h$ restore $F_{m_h}$, since the bottom ratio
was removed. An extra $U_\lambda(b,c)$ is required precisely when
$b-1$ is active in this pair and $\lambda_b>\mu_{b-h}$.
Then $A_{b-1}^h>\sigma_{b-1}\ge\lambda_b$. Every column $c$ to the
right of this group in the interval satisfies
$\mu_{b-h}<c\le\lambda_b<A_{b-1}^h\le\mu_{b-h-1}$,
so has height $h+1$. There is at most one group needing extra hooks.
Its extra hooks divide the product by $F_{m_h+m_{h+1}}/F_{m_{h+1}}$.
Since $h+1$ is not a pair start, the net change merges these two groups
in the multinomial. What remains is a Gaussian multinomial, in
$\mathbb N[Q]$ by the Gaussian recursion, times the restored factorials
for the other pair starts.

\subsection*{Counting factors}
For $\rho=(m)$, use $f_\rho^{\rm act}=\phi^{\rm act}/b_m$.
In \eqref{eq:visible} the denominators of the pair factors of
\eqref{eq:phi-product} cancel exactly. The numerators are brackets of
ordinary monomials since $x_i/y_j$ is divisible by $T$.
The one-row factors leave $(Q)_m\prod_i b_{s_i}$, a Gaussian
multinomial times $\prod_i(T)_{s_i}$. This proves the same count
as in \eqref{eq:core-count}. The empty case is immediate.

Apply Theorem~\ref{lem:core} to the remaining pairs, specializing each
gap to a monomial with nonnegative exponents. All cancellations above
preserve the difference between numerator and denominator hook counts.
The $b$-ratios and Gaussian multinomials have difference zero.
Consequently the total number of brackets is $2n$ by \eqref{eq:integral}.
The signs in \eqref{eq:depth-hooks} convert the oriented local products
back to the hook convention, and reversing all $2n$ signs changes nothing.
Expanding $[Q^aT^b]=(Q-1)T^b\sum_{i<a}Q^i+(T-1)\sum_{j<b}T^j$,
where the sums start at zero, proves \eqref{eq:strong}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use a single pair at depths one and two. Here $V_2=k$, and its
horizontal strip is exactly the set of cells counted by $M$ and $K$.
\end{proof}

\subsection{Removing full columns}
\begin{corollary}\label{cor:active}
Let $R$ be the set of $r>0$ active rows. If $\ell(\nu)>r$ or some
growth in $R$ is less than $t=\nu_r$, then $G_{\mu\nu}^{\lambda}=0$.
Otherwise subtract $t$ from the active row lengths of $\lambda$
and from the first $r$ parts of $\nu$, leaving $\mu$ fixed. One may
repeat this operation and simultaneous transposition before applying
Theorem~\ref{thm:depth}. Its conclusion then holds for the original triple.
\end{corollary}
\begin{proof}
Let $C$ be the set of growing columns. Retain
\[
 \mathcal B=C_\nu f_\nu^{\rm act}
 \prod_{u\in\mu\cap(R\times C)}L_\mu(u)
 \prod_{u\in\lambda\cap(R\times C)}U_\lambda(u).
\]
Outside $R\times C$, \eqref{eq:phi} restores exactly
$L_\mu U_\lambda$ in unchanged columns and $U_\mu L_\lambda$
in fixed rows of changing columns. Thus duality transposes
$\mathcal B$ with $Q,T$ exchanged. At a cell with both row and column
fixed the two products agree.

Expand $P_\nu$ in products $e_{\xi'}$ with $\xi\preceq\nu$.
Every vertical step must use only rows of $R$, so $\ell(\xi)\le r$
is necessary. This excludes $\ell(\nu)>r$. Otherwise
$\xi_r\ge\nu_r=t$ for each contributing term by dominance.
At least $t$ steps therefore use all $r$ rows, proving the vanishing.

On $r$ consecutive rows with well separated lengths, the identity
$P_\nu=(X_1\cdots X_r)^tP_{\nu-(t^r)}$ in $r$ variables gives
\[
 f_\nu^{\rm act}(x,y)=f_{\nu-(t^r)}^{\rm act}(x,Q^{-t}y).
\]
Use the original $R$ on both sides until the hooks have been matched.
The reduced output is a partition,
since the length of a fixed row below an active row is bounded by the
latter's initial length. The identities extend to active endpoints by
rational interpolation in the gaps as in \eqref{eq:core-triangular}.
Indeed in \eqref{eq:vertical} a fixed upper row contributes the same
product along any path, as the lower row passes through the same lengths.
These are precisely the changes of its $b$-ratios. Removing them
leaves only active pairs, regular at the given spacings.

Retain $R$ temporarily even for rows whose growth has become zero.
Each reduced growing column $c$ still uses the same $L_\mu$ hooks.
Match each of its output hooks at $(i,c)$ to the old hook at $(i,c+t)$.
For the last growing row $j$ in that column we have
$\mu_j<c\le\lambda_j-t$. Every inactive row above $j$ contains $c+t$
and every inactive row below it ends before $c$. Hence legs and arms
match. This injection uses old growing columns. The first $t$ full
columns of $\nu$ supply the unused input hooks. Remove newly fixed
rows by the same telescope.

Finally the proof of Theorem~\ref{thm:depth} works inside $\mathcal B$.
In \eqref{eq:depth-column}, if $U_\mu(i-h,c)$ is needed,
$\mu_{i-h}<\lambda_i\le\lambda_{i-h}$ makes that row active.
For $U_\sigma(i,c)$, activity in the smaller strip gives
$\mu_{i-d+1}<A_i^d\le\lambda_i$, so the displaced row is active.
If the other hook is used then
$\lambda_{i+1}>\mu_{i-d+1}\ge\mu_{i+1}$.
Every bottom row is active. These are all the hooks needed for the
cancellations. The count for $\mathcal B$ is the number of its displayed
hooks, including $C_\nu$, and restoring the others gives $2n$.
\end{proof}

\section{Cuts in the sorted growths}\label{sec:sorted}

A cut in the sorted growths can separate rows that are adjacent in
the diagram.  This gives a product formula for a quotient of monic
coefficients.  To pass to integral forms we shall need to know which
poles of each factor survive when adjacent rows meet.

\subsection{The reference coefficient}
Write $s_i=\lambda_i-\mu_i$, $\eta=s^\downarrow$ and
$z_{ij}=x_i/x_j$, with the rows in physical order.
For a vertical step of height $h$, at most $\min(k,h)$ cells
can be added in any given $k$ rows.  Consequently
$[P_\lambda]P_\mu e_{\tau'}$ vanishes unless $\eta\preceq\tau$,
where $e_{\tau'}=\prod_c e_{\tau'_c}$ and $\preceq$ is dominance.
The transition from $e_{\tau'}$ to $P_\tau$ is unitriangular in
this order, by vertical Pieri starting at the empty diagram.
Thus $f_\nu=0$ unless $\eta\preceq\nu$.

For $\tau=\eta$, every prefix of the growth order must attain the
bound at every step.  Taking columns from left to right, the unique
path has intermediate partitions $A^c_i=\min(\lambda_i,\mu_i+c)$.
By \eqref{eq:vertical} the reference coefficient and our quotient are
\begin{equation}\label{eq:reference-H}
 H(x;s)=f_\eta=\prod_{i<j}\prod_{u=0}^{s_j-s_i-1}
             V(z_{ij}Q^{-u}),\qquad R_\nu(x;s)=\frac{f_\nu}{H(x;s)} .
\end{equation}
Empty products are one.  At physical data $H$ is nonzero over
$\mathbb Q(Q,T)$.  Indeed $\mu_i-\mu_j\ge s_j-s_i$ in each
nonempty string, and $j-i\ge1$.

We use $f_\nu$ and $R_\nu$ also at independent spectral coordinates
$x_i$ with $y_i=Q^{s_i}x_i$.  Expand $P_\nu$ in elementary products
and use the vertical step formula on all choices with the prescribed
growths.  This rational expression agrees with the coefficient for
arbitrarily widely separated integer starts.  Such starts are dense
for identities in the gap ratios, since each successive ratio ranges
independently over infinitely many values.  At a physical specialization
the denominators of every step are nonzero for generic $Q,T$, even
on paths through compositions, since every upper-to-lower ratio
has positive $T$-exponent.  The first step that breaks the partition
condition selects a lower row and skips its equal predecessor.  Its
factor $V(T)$ vanishes.  Hence the specialization gives the actual
coefficient, including at overlaps.

\begin{proposition}\label{prop:sorted}
Suppose $\eta\preceq\nu$. Pad with zero parts and order the rows
by decreasing $s_i$, breaking ties arbitrarily. Cut at any collection
of ranks $k$ for which $\sum_{j\le k}\eta_j=\sum_{j\le k}\nu_j$.
For a resulting block $B$ let $\nu_B$ be the corresponding list
of parts and put
\[
 T_B=\min\nu_B,\qquad U_B=\max\nu_B,\qquad
 \rho_B=\nu_B-(T_B^{|B|}),\qquad a_i=s_i-T_B\quad(i\in B).
\]
Then $0\le a_i\le U_B-T_B$ and
\begin{equation}\label{eq:sorted}
 R_\nu(x;s)=\prod_B R_{\rho_B}(x_B;a_B).
\end{equation}
In each factor use the original coordinates in physical order.
One may omit indices of growth zero, with empty factor one.
\end{proposition}

\begin{proof}
Dominance holds inside each block, giving both bounds on $a_i$.
In the elementary expansion of $P_\nu$ only
$\eta\preceq\tau\preceq\nu$ can contribute, so each chosen prefix
equality holds also for $\tau$.  For such indices the expansion
coefficients factor across a cut after $k$ ranks.  Indeed take degree
$\nu_1+\cdots+\nu_k$ in the first $k$ letters.  By
Lemma~\ref{lem:top} this gives the product of the two monic functions
on separate alphabets.  For $e_{\tau'}$ it gives zero unless the
prefix sum agrees, in which case each column of height $h$ splits
into heights $\min(k,h)$ and $(h-k)_+$.  Comparing the two elementary
bases proves the assertion.  Conversely every pair of dominated
indices for the two pieces concatenates to a partition, since the
last part on the left is at least $\nu_k$ and the first on the right
at most $\nu_{k+1}$.  Repetition gives the full factorization.

Each step must realize every one of these splits.  The selections
within the blocks are independent on separated rows.  For two rows
in different blocks a step selecting the row of lower growth must
also select the other row. In a tie we can exchange the two rows
without changing the equality at the cut. Applying the same implication
in both orders shows that they are always selected together.
Thus for $i<j$ the lower row alone is selected exactly $(s_j-s_i)_+$
times, and when this number is positive the upper row alone is never
selected.  The successive pair factors are exactly the string in
\eqref{eq:reference-H}.  Dividing by $H$ therefore leaves a product
of the block quotients.

In $|B|$ letters the determinant translation
$P_{\nu_B}=(\prod_i X_i)^{T_B}P_{\rho_B}$ subtracts $T_B$ from
every growth without changing the monic coefficient.  The reference
strings are unchanged too.  This proves \eqref{eq:sorted} on the
separated grid, hence rationally.  A zero growth splits off by a
further equality at the last positive rank and contributes one.
\end{proof}

A growth equal to the first part of its block splits off by
an equality at the first rank of that block.  Likewise, when
dropping zero growths exposes a positive last part, one may
translate again.  These operations refine the original cuts, since
an equality after subtracting a common part is still an equality
before subtraction.  In applying the hook calculation below we
use the refined rank intervals and the total translation on each.

\subsection{Exchange of endpoints}
We need a denominator bound that remembers both the individual
growths and the width of the multiplier.  We prove it by horizontal
Pieri, then use the freedom to permute the sites to control the
remaining poles by vertical Pieri.

In this subsection write $s$ for any list of growths, $m=\sum s_i>0$,
$\rho\vdash m$, $n_{ij}=\min(s_i,s_j)$ and $L=\sum_{i<j}n_{ij}$.
Define
\begin{equation}\label{eq:exchange-weights}
 \begin{aligned}
 A_m(Z)&=\prod_{r=1}^m(1-Q^{-r}Z),\\
 D_s&=\prod_{i\ne j} A_{n_{ij}}(Qy_i/x_j),\\
 E_s&=(Q/T)^L\,\frac{\prod_i b_{s_i}}{b_m}
               \prod_{i\ne j} A_{n_{ij}}(Ty_i/x_j),\qquad
 b_j=\frac{(T)_j}{(Q)_j}.
 \end{aligned}
\end{equation}
The two occurrences of a pair in $D_s$ use opposite orientations.

\begin{lemma}\label{lem:interpolation}
The function $P_s^\circ=D_s R_\rho(x;s)$ is a Laurent polynomial
in the $x_i$ over $\mathbb Q(Q,T)$.  Suppose two sites $I,J$ have
growths $A\ge B$, respectively, and $1\le k\le B$.  Replace their
growths by $A+k,B-k$ to obtain $s'$.  On $y_I/y_J=Q^{-k}$ exchange
the two outputs, keeping inputs fixed.  On $x_I/x_J=Q^k$ exchange
the two inputs, keeping outputs fixed.  For either exchange,
\begin{equation}\label{eq:exchange}
                 P_s^\circ=(E_s/E_{s'})P_{s'}^\circ
\end{equation}
as a rational identity on the indicated hypersurface.
\end{lemma}

\begin{proof}
On separated rows let $\phi(x,y)=b_m f_{(m)}$ be the one-step
horizontal weight.  For $i<j$, $z=x_i/x_j$, its pair factor in
\eqref{eq:phi-product} is
\[
 \prod_{r=1}^{s_j}
 \frac{1-TzQ^{s_i-r}}{1-zQ^{s_i+1-r}}\,
 \frac{1-zQ^{1-r}/T}{1-zQ^{-r}} .
\]
When $s_i<s_j$, the first quotients with $r>s_i$ and the second
with $r\le s_j-s_i$ give the string in $H$.  In the remaining
second quotients replace numerator and denominator arguments by
their reciprocals, extracting $Q/T$ each time.  Including the
single-row factors gives $\phi/(b_m H)=E_s/D_s$.

We claim that $f_\rho/f_{(m)}$ on this grid is the restriction
of a rational function $h(x,y)$ separately symmetric in the two
lists, with possible coordinate-ratio poles only at
$Ty_i/x_j=Q^u$ for positive integers $u$.  To see this, expand
$P_\rho$ in products of the dual rows $b_jP_{(j)}$, which form
the basis dual to the monomial basis.  For each
product divide its chain coefficient by $\phi(x,y)$.  For one row
the resulting function is one.  For more rows, with last row of
size $j$, sum over $v_i\ge0$, $\sum v_i=j$, and put
$t_i=y_i Q^{-v_i}$.  Multiply the earlier normalized chain at
$(x,t)$ by the cut factor of \eqref{eq:core-cuts},
\[
 \prod_i b_{v_i}
 \prod_{i,j}\prod_{r=1}^{v_i}
    \frac{1-Q^{1-r}y_i/x_j}{1-TQ^{-r}y_i/x_j}
 \prod_{i<j}
    \frac{(T t_i/t_j)_{v_i}(T t_j/t_i)_{v_j}}
         {(Q t_i/t_j)_{v_i}(Q t_j/t_i)_{v_j}}.
\]
The first double product telescopes over successive cuts.  On
$y_i=Q^{s_i}x_i$ a cumulative cut beyond $s_i$ is killed by
the factor with cumulative index $s_i+1$ on the diagonal.  The
other denominators are generically nonzero on this grid.
Thus in building the rational extension we can sum without
upper bounds.  Multiplying the final linear combination by $b_m$
gives $h$.

For independent endpoints each sum is separately symmetric by
permuting the indices of the unrestricted cuts.  The only possible
new poles involving outputs alone are simple poles at
$t_i/t_j=Q^d$, with $-v_i\le d<0$ or $0<d\le v_j$.
As in Lemma~\ref{lem:core-cuts}, pair the choices
$(v_i,v_j)$ and $(v_i+d,v_j-d)$.  The two intermediate coordinates
exchange on the hypersurface.  The cut weights have opposite
principal parts, and the earlier normalized chain is regular there
and has the same value in both terms by induction.  This proves
the claim for any number of rows.

Now $D_sR_\rho=E_sh$ rationally.  In particular $R_\rho$ is invariant
under simultaneous permutations of the input and output sites.
Order the sites temporarily by decreasing growth.  Then $H=1$
and vertical Pieri gives possible gap denominators only of the form
$1-Q^d x_i/x_j$, $d\in\mathbb Z$.  None is associated to
a possible gap denominator of $h$, since $Q,T$ are independent.
It follows that $D_sR_\rho$ is Laurent polynomial.  At either
exchange in the statement $h$ is regular at the generic point and
its two values agree.  This gives \eqref{eq:exchange} without
specializing a quotient by a vanishing horizontal coefficient.
\end{proof}

Return to a block and abbreviate $\rho=\rho_B$, $w=U_B-T_B$.
For $i<j$ set
\[
 m_{ij}=\min(a_j,w-a_i),\qquad
 d_{ij}=\min(a_i,a_j,w-a_i,w-a_j)=m_{ij}-(a_j-a_i)_+ .
\]
Use the common upper-to-lower orientation
\begin{equation}\label{eq:trim-den}
 \begin{aligned}
 D^w&=\prod_{i<j}\prod_{k=1}^{d_{ij}}D^+_{ijk}D^-_{ijk},\\
 D^+_{ijk}&=1-z_{ij}Q^{(a_i-a_j)_++k},\qquad
 D^-_{ijk}=1-z_{ij}Q^{-(a_j-a_i)_+-k}.
 \end{aligned}
\end{equation}
Without the restriction $k\le w-\max(a_i,a_j)$ this is $D_a$
up to a Laurent unit.  The factors are distinct and simple at
independent coordinates.  At each discarded factor the exchange
of Lemma~\ref{lem:interpolation} raises one growth above $w$,
and the new coefficient vanishes by dominance.  Thus $D^wR_\rho$
has no gap poles.

In fact, writing $i^+$ for the next index and treating the
successive ratios $z_{i,i^+}$ as independent, we have
\begin{equation}\label{eq:generic-integrality}
 C_\rho D^w R_\rho\in
       \mathbb Z[Q^{\pm1},T^{\pm1}][z_{i,i^+}].
\end{equation}
Indeed the elementary coefficients of $C_\rho P_\rho$ are integral
polynomials by integral-form polynomiality and the unitriangular
integer change from monomials to elementary products.  The vertical
formula and $1/H$ have denominators with constant term one in
the ratios, so polynomiality over the field gives
\eqref{eq:generic-integrality} by Gauss's lemma.  The same argument
applies with $C_\rho P_\rho$ replaced by a product of at most $w$
elementary functions of total degree $|\rho|$, since every monic
term in that product has width at most $w$.

\section{Contact between rows}\label{sec:contact}

For each block we shall clear the denominator in
\eqref{eq:trim-den} using hooks from the three original partitions.
There are two reasons why the full product $D^w$ may be unsuitable.
When rows are too close, a required hook can have the wrong leg.
Also a hook internal to a group of adjacent rows can specialize to
a factor involving only $Q,T$.  We first identify the hooks that
are available in $C_\mu C'_\lambda H$ after the sorted cut. The
formula \eqref{eq:contact} omits a factor when the same hook is
needed at the boundary of an adjacent group of rows.

\subsection{Components and visible factors}
Fix a nonempty block $B$ and keep its positive residual growths
$a_i$ in physical order.  Write $b_i^*=\mu_i+a_i$ for the residual
output widths.  Join successive retained indices $i<j$ when
\[
 (a_j-a_i)_+\le\delta_{ij}:=\mu_i-\mu_j<m_{ij}.
\]
The first inequality always holds.  Joined rows are physically
adjacent.  Indeed an intervening row of growth at most $T_B$
forces $\mu_i\ge\mu_j+a_j$, and one of growth at least $U_B$
forces $b_i^*\ge\mu_j+w$.  Every omitted row satisfies one of
these growth bounds.  Thus connected components with more than
one row consist of consecutive physical rows.

For a join keep $z_{ij}=Q^{\delta_{ij}}T$.  For successive
unjoined indices introduce a free variable $Z_i$ by
\begin{equation}\label{eq:contact-gap}
 z_{ij}=Q^{m_{ij}}T Z_i,\qquad
 Z_i^{\rm phys}=Q^{\delta_{ij}-m_{ij}}T^{j-i-1}.
\end{equation}
All longer ratios are products of these successive ones.  At a
free gap set the start difference to its minimum $m_{ij}$ and
retain the prescribed differences at joins.  Both the resulting
start and output lists are nonincreasing.  Across a free gap either
$\mu_i\ge b_j^*$ or $b_i^*\ge\mu_j+w$ holds at these minima,
and the same alternative propagates to all pairs spanning the gap
by monotonicity.  In particular the $Q$-exponent of $z_{ij}$ is
at least $m_{ij}$ for any two rows in different components.

For a component $C$ ending in row $\ell$, choose a pair of
partitions in the order of its rows from the table
\begin{equation}\label{eq:contact-pairs}
 \begin{array}{c|cc}
    &\theta_i&\psi_i\\ \hline
  + &\mu_i-\mu_\ell& b_i^*-\mu_\ell\\
  - &b_i^*-b_\ell^*&\mu_i+w-b_\ell^*
 \end{array}
\end{equation}
Only differences within the component occur here.
Write $H(\theta,\psi)$ for \eqref{eq:reference-H} with starting
partition $\theta$ and final partition $\psi$.  Set
\[
 W_C=C_\theta C'_\psi H(\theta,\psi)
 \quad\text{if }|C|>1,\qquad W_C=1\quad\text{if }|C|=1.
\]
The \emph{physical choice} is $+$ if $\ell$ is the last row or
$\lambda_{\ell+1}\le\mu_\ell+T_B$, and $-$ otherwise.  In the latter
case $\mu_{\ell+1}\le\lambda_\ell-U_B$.  Indeed the next growth is
either at most $T_B$, at least $U_B$, or in the same block with an
unjoined gap.  These three cases give the asserted alternatives.

For $i<j$ in different components and $1\le k\le d_{ij}$ put
\begin{equation}\label{eq:contact-visible}
 \begin{aligned}
 c^+&=\mu_j+\min(a_i,a_j)+1-k,&
 c^-&=\mu_j+(a_j-a_i)_++k .
 \end{aligned}
\end{equation}
Retain the corresponding factors in \eqref{eq:trim-den} subject
to the following two exceptions.
\begin{itemize}
 \item Omit $D^+_{ijk}$ if $j+1$ is joined to $j$ and
 $c^+\le\mu_{j+1}+\min(a_i,a_{j+1})$.
 \item Omit $D^-_{ijk}$ if $j-1$ is joined to $j$ and
 $c^->\mu_{j-1}+(a_{j-1}-a_i)_+$.
\end{itemize}
Call the retained factors visible.  Their product $D_{\rm ext}$
and their number $v_B$ count occurrences with multiplicity.
Pairs within one component contribute none.  Define the contact
expression and its hook count by
\begin{equation}\label{eq:contact}
 \begin{aligned}
 \mathcal T_B&=C_\rho R_\rho(x_B;a_B)\,D_{\rm ext}\prod_C W_C,\\
 h_B&=|\rho|+v_B+\sum_{C:\,|C|>1}(|\theta|+|\psi|).
 \end{aligned}
\end{equation}
For an empty block set $\mathcal T_B=1$ and $h_B=0$.

\begin{theorem}\label{thm:contact}
For each choice of orientations in \eqref{eq:contact-pairs},
$\mathcal T_B$ belongs to $\mathbb Z[Q,T,\mathbf Z]$ and vanishes
to order at least $h_B$ at $Q=T=Z_i=1$.  For the physical choices,
\begin{equation}\label{eq:contact-transfer}
 G_{\mu\nu}^{\lambda}(Q,T)
  =\left(\prod_{r=1}^{2n-\sum_B h_B}(1-Q^{u_r}T^{v_r})\right)
                \prod_B\mathcal T_B(Q,T,\mathbf Z^{\rm phys}),
\end{equation}
where $u_r,v_r$ are nonnegative integers with $u_r+v_r>0$.
Consequently it suffices for Macdonald positivity to have
\begin{equation}\label{eq:contact-test}
 (-1)^{h_B}\mathcal T_B(1+X,1+Y,\mathbf 1+\mathbf U)
           \in\mathbb N[X,Y,\mathbf U]
\end{equation}
for each block.  For Jack positivity it suffices that the
homogeneous part of degree $h_B$ in this test have nonnegative
coefficients.
\end{theorem}

\subsection{The physical hooks}
We prove \eqref{eq:contact-transfer} first.  In the reference
path a row $i$ stops growing after step $s_i$.  Earlier steps
select it and contribute no hook ratios in that row.  Later steps
change only the legs there, so the vertical Pieri factors telescope.
Writing $L_\sigma(i,c),U_\sigma(i,c)$ for the lower and upper
hooks, this gives
\[
 C_\mu C'_\lambda H=
 \prod_i\left(
 \prod_{c\le\mu_i} L_\mu(i,c)
 \prod_{c\le\lambda_i}
  L_\lambda(i,c)\frac{U_{A^{s_i}}(i,c)}{L_{A^{s_i}}(i,c)}
 \right).
\]
For $c\le s_i$ the denominator equals $L_\lambda(i,c)$. For
$c>s_i$ its arm agrees with that hook and with $L_\mu(i,c-s_i)$,
and its leg is the smaller of their legs.  Cancel it.  To describe
the remaining factors in row $i$, put
\begin{equation}\label{eq:hook-slots}
 A_h(i)=\min(\lambda_h,\mu_h+s_i),\qquad
 B_h(i)=\max(\mu_h,\lambda_h-s_i).
\end{equation}
The upper hooks are those in row $i$ of the partition $A(i)$ of
row width $\lambda_i$, and the lower hooks are those in row $i$ of
$B(i)$ of row width $\mu_i$.  In particular each $W_C$ with
$|C|>1$ is itself a product of $|\theta|+|\psi|$ hooks.

For this component translate its local upper and lower columns to
the right in row $i$ by the respective offsets
\[
 \begin{array}{c|cc}
    &\text{upper}&\text{lower}\\ \hline
   +&\mu_\ell+T_B&\mu_\ell\\
   -&\lambda_\ell+s_i-U_B&\lambda_\ell-s_i .
 \end{array}
\]
To check the map, subtract the offsets from $A_h(i)$ and $B_h(i)$
for $h\in C$.  By \eqref{eq:contact-pairs} the results are
$\min(\psi_h,\theta_h+\psi_i-\theta_i)$ and
$\max(\theta_h,\psi_h-\psi_i+\theta_i)$ in both cases.  These are
exactly the local widths of \eqref{eq:hook-slots}.  In the first
case the next row has $\lambda_{\ell+1}\le\mu_\ell+T_B$ and
$\mu_{\ell+1}\le\mu_\ell$.  In the second it has
$\mu_{\ell+1}\le\lambda_\ell-U_B$ and
$\lambda_{\ell+1}\le\lambda_\ell$.  Thus the offsets are nonnegative
and bound the corresponding widths of every later row.  No later
row reaches a translated cell.  Both arms and legs are preserved.

For a visible factor $D^+_{ijk}$ use the upper hook in row $i$,
column $c^++T_B$, and for $D^-_{ijk}$ the lower hook in column
$c^-$.  The required column heights are $j$ and $j-1$, respectively.
Indeed
\[
 A_j(i)=\mu_j+T_B+\min(a_i,a_j),\qquad
 B_j(i)=\mu_j+(a_j-a_i)_+ .
\]
When the next or preceding row is joined to $j$, the visibility
conditions give the required strict upper bound for $A_{j+1}(i)$
or weak lower bound for $B_{j-1}(i)$.  Otherwise, by the same
alternatives as at a component end,
\[
 \begin{aligned}
 &\lambda_{j+1}\le\mu_j+T_B
     &&\text{or}&&\mu_{j+1}\le\lambda_j-U_B,\\
 &\mu_{j-1}\ge\mu_j+a_j
     &&\text{or}&&\lambda_{j-1}\ge\mu_j+U_B ,
 \end{aligned}
\]
using the applicable line when that neighbor exists.
The second line follows by comparing its growth with $T_B,U_B$
or using the unjoined gap immediately above $j$.
For the first alternative on each line use $k\le\min(a_i,a_j)$.
For the second use $k\le w-\max(a_i,a_j)$.  These bounds give
$A_{j+1}(i)<c^++T_B$ and $B_{j-1}(i)\ge c^-$, respectively.
Indeed $\mu_{j+1}+s_i\le\mu_j+T_B+a_i+a_j-w$
in the second alternative above, and
$\lambda_{j-1}-s_i\ge\mu_j+w-a_i$ in the second below.
At the resulting heights the upper arm plus one and the lower
arm are $\mu_i-\mu_j+(a_i-a_j)_++k$ and
$\mu_i-\mu_j-(a_j-a_i)_+-k$.  Both $T$-exponents are $j-i$,
as required.

Within either list the row, height and column distinguish all
visible occurrences.  An upper occurrence lies beyond the height
of every translated upper hook in its row.  A lower occurrence
can have the same height as a translated one only when $j=\ell+1$,
where $\ell$ ends the component of $i$.  In orientation $+$,
$c^-\le\lambda_j-T_B\le\mu_\ell$.  In orientation $-$,
$c^-+s_i\le\mu_j+U_B\le\lambda_\ell$.  Thus $c^-$ is at most
the lower offset in either case.  Finally, $C_\rho$ uses the
lower hooks of $\nu$ in its own rank interval strictly to the
right of column $T_B$. No subsequent interval enters these columns.
This accounts for every hook in \eqref{eq:contact} without
repetition.  Since $C_\mu C'_\lambda C_\nu H$ has $2n$ factors,
\eqref{eq:sorted} gives \eqref{eq:contact-transfer}.

\subsection{Cancellation of the omitted exterior factors}
Work first over $\mathbb Q(Q,T)$.  Before any gaps are fixed,
\eqref{eq:generic-integrality} gives the denominator $D^w$.
We show that each omitted exterior factor cancels when the lower
component of the pair acquires its prescribed spacings.  The
weight $E_{s'}$ in \eqref{eq:exchange} may itself vanish on this
specialization, so we must simplify the ratio first.

Use $s=(a_i)$ in that identity, with residual endpoints
$y_i=Q^{a_i}x_i$.  For the pair $i<j$ of growths $a,b$, name the
sites $I,J$ in order of growths $A=\max(a,b)$ and $B_0=\min(a,b)$,
choosing $I=i$ in a tie.  Transfer $k$ units from $J$ to $I$.
For $a\ge b$ the equation $D^+_{ijk}=0$ calls for the output
exchange and $D^-_{ijk}=0$ for the input exchange.  For $a<b$
the exchanges are reversed.  On either hypersurface the factors
of $E_s/E_{s'}$ involving only $I,J$ belong to
$\mathbb Q(Q,T)^\times$.

For a third index $h$ of growth $v$ define two arguments from the
original endpoints,
\[
 \begin{array}{c|cc}
   & \zeta_1 & \zeta_2\\ \hline
  \text{output exchange}&T y_h/x_J&T y_I/x_h\\
  \text{input exchange} &T y_J/x_h&T y_h/x_I .
 \end{array}
\]
Its two contributions to the ratio are the following products,
with $Z=\zeta_1$ in the first line and $Z=\zeta_2$ in the second.
\begin{align*}
 \frac{A_{\min(v,A)}(Q^{A-B_0+k}Z)A_{\min(v,B_0)}(Z)}
      {A_{\min(v,A+k)}(Q^{A-B_0+k}Z)A_{\min(v,B_0-k)}(Z)}
 &=\prod_{B_0-k+(v-A)_+<r\le\min(v,B_0)} (1-Q^{-r}Z),\\
 \frac{A_{\min(v,B_0)}(Q^kZ)A_{\min(v,A)}(Z)}
      {A_{\min(v,B_0-k)}(Z)A_{\min(v,A+k)}(Q^kZ)}
 &=\prod_{\max(B_0,v)-k<r\le\min(v,A)} (1-Q^{-r}Z).
\end{align*}
Indeed on the output exchange
$x_J/x_I=Q^{A-B_0+k}$ and $y_J/y_I=Q^k$, and on the input
exchange $y_I/y_J=Q^{A-B_0+k}$ and $x_I/x_J=Q^k$.
Substitution in \eqref{eq:exchange-weights} gives the left sides.
In the first line the excess of the shifted denominator removes
the indices from $B_0-k+1$ through $B_0-k+\min(k,(v-A)_+)$ when
$v>A$.  In the second line this excess runs from
$\min(v,B_0)-k+1$ through $\min(v,A+k)-k$ when $v>B_0$.
Together with the unshifted denominator this gives exactly the
displayed intervals, with empty products allowed.  Neither
quotient has a remaining pole.

For an omitted upper factor use $h=j+1$, $\delta=\mu_j-\mu_h$.
Then $T y_h/x_j=Q^L$ with $L=v-\delta$.
For an omitted lower factor use $h=j-1$, $\delta=\mu_h-\mu_j$.
Then $T y_j/x_h=Q^L$ with $L=b-\delta$.
In both cases the join gives $1\le L\le\min(v,b)$ and the
omission inequality gives
\[
 L>\min(a,b)-k+(v-a)_+ .
\]
If $a\ge b$, the specified argument is $\zeta_1$ and this inequality
puts $r=L$ in the first product.  If $a<b$, the argument is $\zeta_2$,
the right side is $\max(a,v)-k$, and $r=L$ occurs in the second
product.  Thus the simplified ratio vanishes.  The other factor
$P_{s'}^\circ$ in \eqref{eq:exchange} is Laurent polynomial, so
$P_s^\circ$ vanishes on this specialized hypersurface.

For the multiplicities, prescribe the internal spacings of the
components in order from bottom to top, leaving their common
multiplicative shifts free.  At the step for the component of $j$,
each higher row $i$ still has an independent shift.  Its factors
against different rows of this component have distinct $T$-powers,
and those against one row have distinct $Q$-powers.  Factors
previously removed for lower components are generically nonzero
on the present hypersurface, because a lower shift is still free.
The same holds for the width exclusions from \eqref{eq:trim-den}
by the distinct powers just noted.  Hence the vanishing proves
divisibility by each new omitted binomial in the Laurent ring
even after the earlier divisions.  Subsequent specializations
preserve these polynomial divisions, including when surviving
binomials coalesce.  All internal factors specialize to nonzero
elements of the parameter field.  The exterior factors have
constant term one in the free gap variables.  It follows from
\eqref{eq:generic-integrality} that $\mathcal T_B$ is a polynomial
in $\mathbf Z$ over $\mathbb Q(Q,T)$.

\subsection{Reversing vertical paths}\label{subsec:reverse}
To handle poles in the parameters we will need to reverse paths
in individual components.  Consider $w$ steps on a list of sites,
allowing empty steps.  Reverse their order and replace the selected
set in each step by its complement on those sites.  At new time
$k$ the widths are the old widths at $w-k$ plus $k$.  A path
from $(\mu_i)$ to $(\mu_i+a_i)$ thus becomes one from
$(\mu_i+a_i)$ to $(\mu_i+w)$.  Translation by a common integer
has no effect on step weights.

The product of the internal vertical weights divided by the
internal $H$ is unchanged.  In fact, for a gap $z$ before a step,
the ratio of the old pair weight to the reversed one is $V(z)$
if only the lower row is selected and $1/V(Qz)$ if only the upper
is selected.  The first traversal goes from $z$ to $z/Q$, the
second from $z$ to $Qz$.  Opposite traversals of any edge cancel.
Both other selections contribute one.  The ratio therefore
depends only on the ends and agrees with that of the reference
path, whose reversal is the new reference path.
This calculation takes place first in the fraction field at
independent gaps.  The identity of normalized weights specializes
to the component because both reference products are nonzero at
generic parameters.  We do not invert them in a ring of integral
coefficients.

\begin{lemma}\label{lem:contact-complement}
Let $r$ be the number of retained indices and suppose $0<a_i<w$.
Replace
\[
 x_i\longmapsto Q^{a_i}x_i,\quad a_i\longmapsto w-a_i,\quad
 \rho\longmapsto\rho^*=(w-\rho_r,\ldots,w-\rho_1).
\]
Then $R_\rho$ equals $R_{\rho^*}$ on the new data.
Using the same rectangle width $w$, the free gaps, joins and
visible factors are preserved.  The two choices of $W_C$ are
interchanged.  Thus with opposite orientations only $C_\rho$
changes in \eqref{eq:contact}.
\end{lemma}

\begin{proof}
In $r$ letters define $\iota_w F(X)=(X_1\cdots X_r)^w F(X^{-1})$.
We verify $\iota_w P_\rho=P_{\rho^*}$ using the Macdonald operators
\cite[Ch.~VI, \S3]{Mac}
\[
 D_j=T^{\binom j2}\sum_{|I|=j}
 \left(\prod_{i\in I,\,k\notin I}\frac{T X_i-X_k}{X_i-X_k}\right)
 \prod_{i\in I}\tau_i,\qquad
 D_jP_\sigma=e_j\big((Q^{\sigma_i}T^{r-i})_i\big)P_\sigma ,
\]
where $\tau_i$ sends $X_i$ to $QX_i$.  Directly,
\[
             D_1 \iota_w=Q^w T^{r-1} \iota_w D_{r-1}D_r^{-1}.
\]
In the term shifting $X_i$, inversion changes its coefficient to
$\prod_{j\ne i}(T X_j-X_i)/(X_j-X_i)$ and reverses the shift.
These are the complementary subset coefficient and shift on the
right, since the powers of $T$ in $D_{r-1}$ and $D_r$ differ by
$1-r$.  Thus $\iota_w P_\rho$ has eigenvalue
$\sum_i Q^{w-\rho_i}T^{i-1}$ and is a polynomial with coefficient
one at $X^{\rho^*}$.  This proves the assertion by the simple
spectrum at generic parameters.  In the elementary expansion,
padded to $w$ factors, $\iota_w$ replaces each $e_h$ by $e_{r-h}$.
Reverse their order as well.  The path calculation proves the
assertion for normalized coefficients.

The start difference and $m_{ij}$ both change by $a_i-a_j$.
Hence the joins and free gaps persist, and direct substitution
preserves $d_{ij}$ and both binomials in \eqref{eq:trim-den}.
The two columns in \eqref{eq:contact-visible} increase by $w-a_i$
and $a_i$, respectively, as do their neighboring thresholds.
Finally the new input and output widths are $b_i^*$ and
$\mu_i+w$.  They exchange the two rows of the table
\eqref{eq:contact-pairs}.
\end{proof}

\subsection{Parameter divisors}
It remains to prove that the coefficients in the free gaps have
no parameter denominators.  We first work over
$\mathcal A=\mathbb Q(Q)[T,T^{-1}]$.  The reason for keeping $Q$
generic is that we shall divide by $Q^d-1$ for $d\ne0$ to recover
the selected sites of a vertical step.

Expand $C_\rho P_\rho$ into elementary products.  Each has at most
$w$ factors by dominance.  Pad to $w$ steps with $e_0=1$ and fix,
at every step, the number of sites chosen in each component.
The choices within components are now independent, but their
weights are coupled by the exterior pairs.  We separate those
weights by expanding at $\mathbf Z=0$.  A ratio across two
components is a nonempty interval product of free variables times
a Laurent monomial in $Q,T$.  Thus each exterior $V$ or $1/V$
has a power series over $\mathcal A$, with constant term one.

Factor out the initial coordinate of the first site of each
component from every state of that component.  Its remaining
coordinates $u_i$ are units in $\mathcal A$.  We claim that
each coefficient of the exterior expansion is a sum of products
of symmetric Laurent polynomials in these component spectra,
separately at each time, with scalars in $\mathcal A$.  The exterior
part of $1/H$ is fixed.  For the path part, take a formal logarithm.
Between two components at a given step the terms of degree $d$
in their relative scale are scalar multiples of
\[
       \left(\sum_{i\ \mathrm{unselected}}u_i^d\right)
       \left(\sum_{j\ \mathrm{selected}}u_j^{-d}\right),
       \qquad d\ge1 ,
\]
with $i$ in the upper component and $j$ in the lower.
A selected coordinate is multiplied by $Q$ and every other coordinate
stays fixed. Thus if $u'$ denotes the next spectrum and $I$ the selected set,
\[
      \sum_{i\in I}u_i^d=
       \frac{\sum_i (u'_i)^d-\sum_i u_i^d}{Q^d-1}
                     \qquad(d\in\mathbb Z\setminus\{0\}).
\]
Subtraction gives the unselected sum.  Exponentiating proves
the claim, since each free-gap coefficient involves only finitely
many terms.

Consider one such product.  For each component with orientation
$-$ apply the path reversal just proved.  At the corresponding
times it multiplies the coordinates by a common unit, preserving
symmetric Laurent polynomials.  Translate the starting partition
by the constant in \eqref{eq:contact-pairs}.  Thus for either
orientation we can use ordinary paths from $\theta$ to $\psi$,
with their own reference normalization.  On multiplying by $W_C$
this normalization cancels \emph{before} any question of regularity
over $\mathcal A$ arises.  A singleton has internal weight one
and fixed states.  For every larger component we are left with
a functional of the form
\begin{equation}\label{eq:component-operator}
 C'_\psi[P_\psi]\,
 S_w\, e_{h_w}\, S_{w-1}\cdots e_{h_1}\,S_0(C_\theta P_\theta).
\end{equation}
Here $e_{h_j}$ denotes multiplication for the prescribed local
step size, and $S_j$ acts diagonally on $P_\sigma$ by a symmetric
Laurent polynomial of the spectral coordinates
$Q^{\sigma_i}T^{r-i}$ in $r=|C|$ letters.  The common change of
scale is absorbed in its coefficients.  Invalid additions vanish
as in the reference calculation.

We check \eqref{eq:component-operator} over $\mathcal A$.  Each
$S_j$ preserves the lattice of symmetric polynomials over this
ring.  For the elementary Macdonald operators the only variable
denominator needed is a Vandermonde, and the
alternating numerator is divisible by it.  The inverse of the
last operator, a simultaneous inverse shift times a power of $T$,
also preserves it.  These operators generate all symmetric Laurent
polynomials in their eigenvalue coordinates.  The initial vector
is integral.  For the last functional work first in the stable
ring.  By the norm identity,
\[
              C'_\psi[P_\psi]F=\langle C_\psi P_\psi,F\rangle_{Q,T}.
\]
The integral form has coefficients in $\mathbb Z[Q,T]$ in the
basis of products of dual rows.  Indeed the Macdonald involution
takes this basis to elementary products and takes the integral
form to the integral form of the conjugate partition with
parameters exchanged.  Duality with the monomial basis proves
regularity of the functional, even at roots of unity in $T$.
It descends to $r$ letters by lifting each monomial symmetric
function with its given index, since longer monic functions vanish
under specialization.  Thus \eqref{eq:component-operator} lies
in $\mathcal A$.

Every coefficient in the expansion is therefore regular over
$\mathcal A$.  The polynomial $D_{\rm ext}$ also has coefficients
there.  Since the complete expression is already polynomial in
$\mathbf Z$ over the fraction field, its Taylor coefficients
are precisely its polynomial coefficients.  This proves
$\mathcal T_B\in\mathcal A[\mathbf Z]$, regardless of how many
internal factors coincide.

To recover integral coefficients use \eqref{eq:generic-integrality}
\emph{before} the contact specialization.  Substitute the prescribed
ratios, multiply by $\prod_C W_C$, and divide by the internal and
omitted factors of $D^w$.  Their product is primitive over
$\mathbb Z[Q^{\pm1}]$ as a Laurent polynomial in $T,\mathbf Z$,
since every binomial has constant term one in $T$ and strictly
positive $T$-exponent in its other term.  Gauss's lemma removes
all integer and pure $Q$ denominators.  Only negative powers
of $Q,T$ remain to be excluded.

For this last step return to the vertical expression.  At a ratio
$Q^aT^b$ times a free monomial, $b\ge1$, the two numerator
$Q$-exponents of $V$ are $a,a-1$, just as in its denominator.
Thus the $Q$-valuation is zero for every nonzero factor.
At $T=0$ the denominator is a unit and the numerator has no
negative exponent.  In the reciprocal factors from $1/H$, the
only potentially vanishing denominator at $T=0$ has the
form $1-Q^a\prod Z_i$.
If no gap occurs, $a\ge1$ by the reference string in
\eqref{eq:reference-H}.  Hence the reciprocal factors also have
nonnegative valuation.  The visible factors have nonnegative
exponents by the bound after \eqref{eq:contact-gap}, and the
$W_C$ are ordinary hook products.  This proves polynomiality.

\subsection{Order and the Jack limit}
Use $Q=e^\varepsilon,\ T=e^{p\varepsilon}$ and
$Z_i=e^{g_i\varepsilon}$ with generic $p,\mathbf g$.
In the vertical expression each binomial in a pair denominator
vanishes to first order, and each binomial of the numerator either
does so or vanishes identically.  For $H$ every numerator binomial vanishes
to exactly first order by the reference inequalities.  The monic
elementary coefficients have finite Jack limits.  Thus $R_\rho$
is bounded, and the $h_B$ hook factors in \eqref{eq:contact}
show that the order is at least $h_B$ for generic tangent vector
$(1,p,\mathbf g)$.  A nonzero homogeneous polynomial cannot
vanish on all these vectors.  This gives the asserted order at
the all-ones point.

Equivalently the Jack test polynomial is
\begin{equation}\label{eq:jack-contact}
 \mathcal T_B^{\rm J}(p,\mathbf g)=
 \lim_{\varepsilon\to0}
 \frac{\mathcal T_B(e^\varepsilon,e^{p\varepsilon},
                       (e^{g_i\varepsilon})_i)}{(-\varepsilon)^{h_B}}.
\end{equation}
It is the degree-$h_B$ part of \eqref{eq:contact-test} at
$(X,Y,\mathbf U)=(1,p,\mathbf g)$ and has degree at most $h_B$.
In it a binomial $1-Q^aT^b\prod Z_i$ contributes
$a+bp+\sum g_i$, and $V$ at additive gap $z$ becomes
$(z-p)(z-1+p)/(z(z-1))$.  This degree argument avoids an
assumption that the reciprocal internal reference product stays
bounded under dilation of additive gaps.

Finally substitute $X=\alpha\gamma$, $Y=\gamma$ and
$U_i=(1+\alpha\gamma)^{\delta_{ij}-m_{ij}}(1+\gamma)^{j-i-1}-1$
in \eqref{eq:contact-test}.  These substitutions have nonnegative
coefficients and zero constant term.  The order just proved
allows division by $\gamma^{h_B}$, and every remaining factor
in \eqref{eq:contact-transfer} can be divided by $1-T$ individually.
This proves the sign implication.  The constant coefficient in
$\gamma$ uses only the degree-$h_B$ part of each shifted expression,
which is recovered from \eqref{eq:jack-contact} by homogeneity.
This proves Theorem~\ref{thm:contact}.

For fixed $|\rho|$ the test involves only finitely many growth lists,
sets of joins, internal spacings and orientations.  The variables
in \eqref{eq:contact-gap} retain all larger gaps and all intervening
rows.  With no joins the proof also applies to an elementary
product in place of $C_\rho P_\rho$ as in
\eqref{eq:generic-integrality}.  In this case the hook count and
the degree bound in the Jack limit are $2\sum_{i<j}d_{ij}$.

\section{Arbitrary placements of the blocks}\label{sec:placements}

Fix a block in \eqref{eq:sorted}, with multiplier $\rho$ of width $w$
and residual growths $a_i$ in physical order.  After separating full
rows and omitting zero growths, write $\ell$ for the number of rows.
Row indices here run from top to bottom.  The centered recurrences
always take the same rows in reverse order.
We use the contact polynomial \eqref{eq:contact} with independent gaps
$\mathbf Z$.  Put
\[
 \mathcal A_\rho=(-1)^{h_B}\mathcal T_B,\qquad
 \overline C_\rho=(-1)^{|\rho|} C_\rho .
\]
Thus all individual hooks in $\mathcal A_\rho$, including the visible
external factors, are oriented as $[z]=z-1$.  We use $\overline W$
for a component weight with the same change of orientation.

\begin{proposition}\label{prop:placements}
Suppose $0<a_i<w$ and $\sum_i a_i=|\rho|$.  For either choice
of orientation at each nonsingleton component, the polynomial
$\mathcal A_\rho$ has nonnegative integral coefficients in
$Q-1,T-1$ and the $Z_i-1$ whenever one of the following conditions holds.
\begin{enumerate}
\item $\rho=(w)$,
\item $\rho=(w,v)$ with $1\le v\le w$ and $\max_i a_i=w-1$,
\item either of these cases after simultaneously replacing $\rho$
by its complement in $w^\ell$ and $a_i$ by $w-a_i$, keeping $w$ fixed.
\end{enumerate}
\end{proposition}

There are two ways that a contact can simplify the coefficient.
A double column away from a longest row can force a saturated
growth after deletion.  At saturation the coefficient is a single
quotient of products, and polynomiality alone controls its sign.
The contacts still to be considered meet one longest row.  They
shorten the reflected interval in the trace of
\eqref{eq:core-trace}.  We will locate the factors for this shorter
interval in the \emph{original} contact polynomial.

\subsection{A single product at saturation}

Keep the offsets at joins fixed.  Give successive components
arbitrarily large independent integral separations, taking the
retained rows to be consecutive in the resulting auxiliary diagram.
In \eqref{eq:contact-gap} this sets each $Z_i$ to an arbitrarily
large power of $Q$.  This grid is Zariski dense over $\mathbb Q(Q,T)$
by the univariate root bound in each variable.  Thus identities of
rational functions established on the grid hold in the independent
gaps.  The original spacings, including those across omitted rows,
are restored by Theorem~\ref{thm:contact}.

\begin{lemma}\label{lem:terminal}
Suppose the data on this grid have a row multiplier, or a two-row
multiplier for which double deletion leaves an empty strip or a
growth equal to the reduced first part.  Then $\mathcal A_\rho$
has nonnegative shifted coefficients.  The same holds for the
simultaneous complement if its width is also $w$.
\end{lemma}

\begin{proof}
We can discard zero coefficients.  We claim that $R_\rho$ on the
grid is a quotient of products of the following binomials, without
any monomial prefactor.
\begin{equation}\label{eq:terminal-binomials}
 \begin{aligned}
  &1-Q^aT^b &&(a,b\ge0,\ a+b>0),\\
  &1-Q^aT^b Z_i\cdots Z_j &&(a,b\in\mathbb Z,\ i\le j).
 \end{aligned}
\end{equation}
We use the conventional $1-z$ orientation for this claim.
Each vertical factor of the saturated path in $H$ has this form
as a quotient.  Indeed, when the lower row alone moves, the current
difference of row lengths is positive, and its variable part is the
sum of the intervening separations.  For a fixed horizontal Pieri
step, only the columns containing new cells occur in the hook ratios.
Such a column is a row start plus a bounded offset.  A contributing
hook is weakly above the new cell, so its arm uses a start difference
in the upper-minus-lower order.  The legs and the list of cells in
the product are fixed once the separations are sufficiently large.
This gives \eqref{eq:terminal-binomials} in the same variables,
and proves the claim for a row by Pieri.

For two rows use the two-letter identity in
Lemma~\ref{lem:doubles}.  The common scalar in the deletion is a
quotient of two path weights.  In the first step take the upper
cells of all doubles and every singleton, then take the lower cells.
The intermediate partition is the upper endpoint of the allowed
range in every row.  After deletion the same partition gives the
whole horizontal strip in the first step and the empty second step.
Let $\omega,\widehat\omega$ denote these two nonzero path weights, with
hats indicating deletion.  Comparing the coefficients in the
two-letter identity gives
\[
       R_\rho=\frac{\omega}{\widehat\omega}
         \frac{b_{\widehat\rho}}{b_\rho}
         \frac{\widehat H}{H}\widehat R_{\widehat\rho}.
\]
Here the $b$'s are hook ratios at fixed multipliers.  This
comparison requires no division by a possibly vanishing structure
constant.

For a nonempty reduced strip, split off a growth equal to the first
part by \eqref{eq:sorted}.  The remaining ratio is the one for a
row.  To evaluate it, we may leave the saturated row at its reduced
start with zero growth. Indeed $\widehat\mu_i\ge\widehat\lambda_{i+1}$
at the frozen row, so the strip remains horizontal. This preserves the
spectral distances and the block quotient by Proposition~\ref{prop:sorted}.
The reduced monic coefficient
is this ratio times the reduced saturated product.  An empty strip
has coefficient one.  This proves the claim, since deletion changes
row starts and ends by fixed amounts within the components.

By Lemma~\ref{lem:contact-complement} the same $R$ works on the
complementary side, with the orientations interchanged.  The additional
factors in \eqref{eq:contact} have the forms
\eqref{eq:terminal-binomials} on either side.  Over $\mathbb Q(Q,T)$
each gap binomial is irreducible, being primitive and linear in its
first gap.  Associates coincide by their constant terms.  Hence
polynomiality in Theorem~\ref{thm:contact} cancels every gap denominator
exactly.  The remaining pure quotient is the constant coefficient
in the gaps.  It is a polynomial of valuation zero in each of $Q,T$.
Each remaining gap factor has $Q$-valuation $\min(0,a)$ and
$T$-valuation $\min(0,b)$.  Valuations add in a product, so
polynomiality forces every such $a,b$ to be nonnegative.

Now orient all factors as brackets.  This gives exactly
$\mathcal A_\rho$, since Pieri weights and normalization ratios have
equal numbers of factors upstairs and downstairs.  Group the pure
brackets by their primitive monomial $U=Q^rT^s$, $\gcd(r,s)=1$.
The cyclotomic factors of $U^k-1$ are irreducible in the rational
Laurent ring by a unimodular change of variables, and different
primitive directions give nonassociate factors.  Thus all surviving
multiplicities are nonnegative.  Each cyclotomic polynomial has
nonnegative coefficients in $U-1$.  Indeed, a conjugate pair of roots
$e^{\pm i\theta}$ contributes
\[
              (U-1)^2+2(1-\cos\theta)U,
\]
and the real roots give $U-1$ and $U+1$.  Integrality follows after
collecting the conjugates.  The surviving gap brackets also have
nonnegative shifted coefficients.  The net number of simple factors
at one is $h_B$, since each original binomial contributes one.
\end{proof}

\subsection{The remaining configurations}

For a row, any join gives overlapping cells and hence zero by Pieri.
Lemma~\ref{lem:terminal} handles the other row cases and their
complements.  In particular $\ell=3$, $\rho=(w,w)$ is covered.
By Lemma~\ref{lem:contact-complement} we may now work on the two-row
side and return to the complementary hook product at the end.
Choose any row $D$ of maximum growth and set
\[
 M=a_D=w-1,\qquad K=\sum_{i\ne D}a_i=v+1,\qquad
 N=w-v=M+2-K .
\]
On the separated grid a triple column gives zero.  Otherwise let
$k$ count double columns and $k_D$ those meeting $D$.  If $v<k$ the
coefficient vanishes by Lemma~\ref{lem:doubles}.  After deletion the
first part exceeds the remaining growth at $D$ by
\[
                     (w-k)-(M-k_D)=1-(k-k_D).
\]
For $i,j$ distinct from $D$ we have $a_i+a_j\le w$. Indeed their
total is at most $K\le w+1$, and equality with $w+1$ would require
$\ell=3$ and $\rho=(w,w)$, already treated. Thus $m_{ij}=a_j$ for
$i<j$ away from $D$. Every such join gives a double missing $D$. In that
case a growth is too large, giving zero by dominance, or saturation
holds and Lemma~\ref{lem:terminal} applies.

Henceforth every join meets $D$.
Write $A,B'$ for the joined neighbors just above and just below $D$,
respectively, with growths $n_1,n_2$ taken as zero when absent.
The lower bound on start differences from the partition condition
and the strict upper bound for a join force
\[
                \mu_A=\mu_D+M-n_1,\qquad \mu_{B'}=\mu_D
\]
when the respective neighbors occur.  Each is entirely covered by
the interval of $D$.  Hence $k=n_1+n_2$ and $m=M-n_1-n_2\ge0$, since a
negative value would force a triple.  The reduced first part is $m+1$.
Any other surviving growth greater than $m$ again gives zero or
saturation.  If $m=0$ some other growth must survive, since the
reduced first part is one.  We are left with
\begin{equation}\label{eq:fused-range}
          m\ge1,\qquad a_j\le m \quad(j\text{ outside the component of }D).
\end{equation}
This includes the case without joins, when $n_1=n_2=0$.

\subsection{The scalar and the shorter reflected interval}

Use $y_i=x_iQ^{a_i}$ for the residual endpoints.  Here $a_i$
denotes a growth, so an ordinary site in the centered recurrences
has $q_i=Q^{a_i}$.  For $i<j$ put
$G=G_{ij}=x_i/y_j$, $r=\min(a_i,a_j)$ and $s=\max(a_i,a_j)$,
and set
\[
       D_{ij}^{\mathrm{full}}=(G)_r(GQ^{s+1})_r,\qquad
       E_{ij}=(GQ/T)_r(GTQ^s)_r .
\]
For the one-step dual Pieri coefficient $\phi$ we have
\begin{equation}\label{eq:placement-row}
       \frac{\phi}{H}=
       \prod_i\frac{(T)_{a_i}}{(Q)_{a_i}}
       \prod_{i<j}\frac{E_{ij}}{D_{ij}^{\mathrm{full}}} .
\end{equation}
Indeed by \eqref{eq:phi-product} the pair in $\phi$ is
\[
 \frac{(GQ/T)_{a_j}(GTQ^{a_i})_{a_j}}
      {(G)_{a_j}(GQ^{a_i+1})_{a_j}}.
\]
When $a_i<a_j$, the last $a_j-a_i$ factors in the first quotient
and the first $a_j-a_i$ in the second give exactly the corresponding
vertical product $\prod_{h=a_i+1}^{a_j} V(GQ^h)$ in $H$.
This proves \eqref{eq:placement-row} first
on horizontal strips, then rationally in the gaps.

On a pair meeting $D$, the inverse product in
\eqref{eq:core-scalar} is $D_{ij}^{\mathrm{full}}/E_{ij}$ in either order.
Cancel it before imposing the joins. The resulting identity can be
evaluated there since the vertical expansion in Section~\ref{sec:sorted}
is regular at physical spacings. The factor $(Q)_M$ cancels
the distinguished factorial and
$(T)_M/(TQ^N)_{K-2}=(T)_N$.  Thus
\begin{equation}\label{eq:placement-scalar}
\begin{aligned}
 \overline C_\rho R_\rho
    &= S\,\Delta
       \prod_{\substack{i<j\\ i,j\ne D}}
                     \frac{E_{ij}}{D_{ij}^{\mathrm{full}}},\\
 S  &= [TQ^{M+1}](T)_N(Q)_{K-1}\frac{[T]}{[Q]}
             (T^2Q^N)_{K-2}
             \prod_{i\ne D}\frac{(T)_{a_i}}{(Q)_{a_i}} .
\end{aligned}
\end{equation}
In particular the scalar uses every original width.

Normalize the reflected ends to $(X_D,R_D)=(C,1)$ with
$C=T^2Q^M$, and keep $d=T/Q$.  The neighbors have ends
$(C/Q^{n_1},C)$ and $(1,Q^{n_2})$ when present.  In the residue formula
\eqref{eq:core-residue} a site contributes
\[
                  \frac{(z-X_i)(z-R_i/d)}
                       {(z-R_i)(z-X_i/d)} .
\]
The factors of the component cancel to a single such factor with
ends $(C/Q^{n_1},Q^{n_2})$.  The canceled right endpoints have zero residue since
the remaining denominators there are nonzero for generic $Q,T$
and independent exterior gaps.  After dividing all coordinates by
$Q^{n_2}$, the new reflected interval has ends $(T^2Q^m,1)$.
The ordinary total becomes $K-n_1-n_2$, so $c=C/Q^K=d^2Q^N$ is unchanged.
Consequently $\Delta$ in \eqref{eq:placement-scalar} is precisely
the centered expression \eqref{eq:core-centered} on the shorter list.
We use that rational identity also with a single remaining ordinary
row.  Its proof uses only the signed endpoints and their product
ratio.  An empty ordinary list gives the empty sum.

\subsection{The factors inside the component}

We now multiply \eqref{eq:placement-scalar} by the oriented
component weights and visible exterior brackets as in
\eqref{eq:contact}.  The new reflected diagonal needs $[TQ^{m+1}]$.
Without a join this is the first factor of $S$.  With a join the
following calculation supplies it separately, for either orientation
in \eqref{eq:contact-pairs}.

For one joined neighbor of width $b$, put $m=M-b$. In the table
above and below refer to diagram order relative to $D$. The
component diagrams $(\theta,\psi)$ are
\[
 \begin{array}{c|cc}
    &+&-\\ \hline
  \text{neighbor above}&((m),(M,M))&(\varnothing,(m+1,1))\\
  \text{neighbor below}&(\varnothing,(M,b))&((m),(m+1,m+1)).
 \end{array}
\]
With empty start the oriented upper hooks alone contain
$[TQ^{m+1}]$.  For $((m),(e,e))$ the saturated path contributes
\[
           \prod_{j=1}^m V(TQ^j)
             =\frac{(Q)_m(T^2)_m}{(TQ)_m(T)_m}.
\]
Multiplying by $(T)_m(Q)_e(TQ)_e$ leaves the required bracket
since $e\ge m+1$.  No other internal pair occurs in
\eqref{eq:placement-scalar}.

Suppose both neighbors occur.  Put $u=M-n_2$, $b=M-n_1$ and
$h=\min(n_1,n_2)$.  The two diagrams are now
\[
 ((b),(M,M,n_2)),\qquad ((u,u),(M+m+1,u+1,u+1)).
\]
For the outside pair define
\[
 J(r,s)=\prod_{s<j\le r}V(T^2Q^j)
   =\frac{(TQ^{s+1})_e(T^3Q^s)_e}
          {(T^2Q^{s+1})_e(T^2Q^s)_e},
 \qquad e=(r-s)_+.
\]
In the first diagram the first two rows give the preceding vertical
product with $m$ replaced by $b$, and the last two give one.  In the
second diagram the first two give one and the last two give that
product with $m$ replaced by $u$.  Multiplying by the hooks of
$\theta,\psi$ and the outside pair gives
\begin{align*}
 \overline W_+
  &=(Q)_b(T^2)_b(TQ^{b+1})_{n_1}
            (T^2Q^{u+1})_{n_2}(Q)_u(Q)_{n_2} J(b,u),\\
 \overline W_-
  &=(Q)_b(Q)_u(Q)_{u+1}(T^2)_u^2
            (T^2Q^{b+1})_{u+1}[TQ^{u+1}]J(u,b).
\end{align*}
The two upper hook products before cancellation are
$(TQ)_M(T^2Q^{u+1})_{n_2}(Q)_u(Q)_{n_2}$ and
$(Q)_b(T^2Q^{b+1})_{u+1}(TQ)_{u+1}(Q)_{u+1}$.

The sole internal pair left in \eqref{eq:placement-scalar} has
$G_{A B'}=T^2Q^m$, hence
\[
       D_{A B'}^{\mathrm{full}}
             =(T^2Q^m)_h(T^2Q^{M-h+1})_h .
\]
In $\overline W_+$ cancel the denominator of $J(b,u)$ against
the end of $(T^2)_b$ and the beginning of $(T^2Q^{u+1})_{n_2}$.
In $\overline W_-$ use one copy of $(T^2)_u$ and the beginning of
$(T^2Q^{b+1})_{u+1}$ for $J(u,b)$.  The two strings left in each
case start at $Q$-exponents $0$ and $\max(u,b)+1=M-h+1$.
Their lengths are $\min(u,b)=m+h$ and, respectively, $h$ or $m+h+1$.
Thus both strings of $D_{A B'}^{\mathrm{full}}$ cancel.  The first
string of $E_{A B'}$ is $(TQ^{m+1})_h$, giving the new diagonal.

\subsection{Exterior factors and the centered expansion}

Call a row outside the component of $D$ an exterior row. Since
$a_i+a_j\le w$ for pairs avoiding $D$, \eqref{eq:trim-den} allows the full
$r$ factors of each string for these pairs before the omissions in
\eqref{eq:contact-visible}.

A pair ending at an exterior row has no omissions.  For an exterior
row $j$ of width $a$ above the component, consider the pairs
$(j,A)$ and $(j,B')$ when present.  The only possible omission on
$(j,A)$ is the upper bracket, but its test column satisfies
\[
            c^+>\mu_A=\mu_D+M-n_1\ge\mu_D+a .
\]
On $(j,B')$ only the lower bracket could be omitted, and
$c^-\le\mu_D+n_2\le\mu_D+M-a$.  Both tests therefore retain the
brackets.  All full denominators between different components
in \eqref{eq:placement-scalar} cancel, leaving their $E$ factors.

For a pair between components, $x_i/x_j$ is divisible by
$TQ^{\min(a_j,w-a_i)}$ as an ordinary monomial in $Q,T,\mathbf Z$.
Indeed at any intervening unjoined boundary the upper start is
at least the lower end, or the upper end is at least the lower
start plus $w$, at the minimum allowed spacing.  The chosen
inequality propagates outwards by monotonicity of starts and ends.
Thus $G_{ij}/T$ is ordinary whenever $a_i+a_j\le w$.
In particular every exterior $E$ just obtained consists of
brackets of ordinary monomials.

For an exterior row of width $a$ let $G$ be its gap with the
original $D$, always the upper start divided by the lower end.
The gap $G'$ to use with the shorter reflected interval is
$GQ^{n_1}$ above the component and $GQ^{n_2}$ below.  Indeed after the
rescaling the ordinary site has start $G'TQ^m$ above and end
$T/G'$ below.  The two required pair brackets in
Lemma~\ref{lem:core-slots} are consequently
\begin{equation}\label{eq:fused-exterior}
                      [G'Q^{a-1}],\qquad [G'Q^{m+1}].
\end{equation}
The table gives their sources, with the upper row first in each
pair, reversing the order in \eqref{eq:core-slots}. An entry $E_{ij}$ in
the first column of sources means the last factor of the string
$(G_{ij}TQ^s)_r$.  In the second it means the first factor of
$(G_{ij}Q/T)_r$.
\[
 \begin{array}{c|cc|cc}
  &\multicolumn{2}{c|}{\text{gaps with neighbors}}
  &\multicolumn{2}{c}{\text{sources in \eqref{eq:fused-exterior}}}\\
  j\text{ above}&G_{jA}=G/T&G_{j B'}=GTQ^{M-n_2}
          & E_{jA}& E_{jB'}\\
  j\text{ below}&G_{B'j}=G/T&G_{Aj}=GTQ^{M-n_1}
          & E_{B'j}& E_{Aj}
 \end{array}
\]
For instance the first entry above gives $[GQ^{a+n_1-1}]$ and
the second gives $[GQ^{M-n_2+1}]$.  If the indicated neighbor is
absent, use the lower or upper bracket, respectively, of the
original pair with $D$.  These are exactly $[GQ^{a-1}]$ and
$[GQ^{M+1}]$, since $d_{jD}=1$ in unordered notation.  The lower
bracket for an exterior row above can be omitted only if $A$
is present, and the upper one only if $B'$ is present.  Below
the component neither is omitted.  This verifies the substitutions
also when there are no joins.

For a pair with $D$ the preceding spacing bound says
$GQ^{a-1}/T$ is ordinary.  Hence so is $G'Q^{a-1}/T$.
In particular the two brackets in \eqref{eq:fused-exterior} and
the two ratios
\[
                 Q^aG'/T,\qquad T^2Q^m G'/T
\]
have ordinary monomial arguments, using $a\le m$.
These ratios are exactly the neighboring increments across the
reflected site in the path recurrences of
Lemma~\ref{lem:core-slots}.  The remaining increments use ordinary
horizontal gaps.  Thus the same expansions apply even when $G'/T$
itself has a negative exponent.

For two exterior rows $i<j$, the required pair brackets are
$[G_{ij}Q/T]$ and $[G_{ij}TQ^{a_i+a_j-1}]$.  They use the first
factor of the first string and the last of the second in $E_{ij}$.
The ordinary diagonal at $j$ uses $[TQ^{a_j-1}]$ from $(T)_{a_j}$.
All these occurrences are disjoint from one another and from those
used in \eqref{eq:fused-exterior}.  The path expansion uses each
occurrence at most once in a summand, even for strings of length one.

It remains to cancel the factorials in $S$.  A term of the pair
sum in \eqref{eq:core-centered} contains $[Q^{a_i}][Q^{a_j}]$
at distinct exterior rows.  Decrease the corresponding denominator
factorials by one each.  Their product with the unchanged
factorials, including those of the joined rows, now has total
index $K-2$.  The numerator $(Q)_{K-1}/[Q]$ gives a Gaussian
multinomial times $[Q^{K-1}]/[Q]$.  A single-index term occurs
only for $N>0$.  It removes one factorial end, giving a Gaussian
multinomial of total $K-1$, and $c/d-d=d[Q^N]$ gives the geometric
sum $[Q^N]/[Q]$ up to a monomial.  The possible extra denominator
$c-d=d[TQ^{N-1}]$ uses the last bracket of $(T)_N$.
Thus $N=1$ uses $[T]$ there, $N=0$ needs no such factor, and
$K=2$ allows empty strings throughout.  In particular the factor
\begin{equation}\label{eq:reserved-string}
                         (T^2Q^N)_{v-1}
\end{equation}
of $S$ is still unused.

After expanding the Gaussian multinomials and geometric sums we
have positive integral multiples of Laurent monomials times
exactly $h_B$ ordinary brackets per term.  Indeed $S$ has net
count $1+N+K-1+K-2=M+K$, each $E/D^{\mathrm{full}}$ and each centered
term has net count zero, and the added hooks give the remaining
count in \eqref{eq:contact}.  Omit identically zero terms.
As in Theorem~\ref{lem:core}, a negative exponent in any monomial
prefactor would give a negative minimum degree under some strictly
positive integral weighting of $Q,T,\mathbf Z$.  All lowest
terms have sign $(-1)^{h_B}$, contradicting polynomiality.  This
proves the shifted sign on the two-row side.

\subsection{The complementary multiplier}

The preceding calculations allowed either orientation.
By Lemma~\ref{lem:contact-complement}, passing to the complementary
data now changes only the lower hook product of the multiplier.
For a row the quotient is $\prod_{j=2}^{\ell-1}(T^j)_w$.
For $(w,v)$ the complementary partition is $(w^{\ell-2},N)$,
where $\ell\ge3$ when both multipliers have width $w$.
Splitting each full row into its rightmost $v$ cells and the
remaining $N$ cells gives
\[
 \frac{\overline C_{(w^{\ell-2},N)}}{\overline C_{(w,v)}}
  =\frac{(T^2)_N}{(T^2)_v}
        \prod_{j=2}^{\ell-2}(T^j)_v(T^{j+1}Q^v)_N .
\]
For $\ell\ge4$ the $j=2$ term supplies the denominator.
For $\ell=3$, $N=0$ the complement is a row.  For $\ell=3$,
$N\ge1$ the quotient becomes $(T^2Q^v)_N/(T^2Q^N)_v$.
Combining it with \eqref{eq:reserved-string} leaves
$(T^2Q^v)_{N-1}$.  In this last cancellation one can use the
termwise expansion before the minimum-degree argument, with the
count adjusted by the difference of the two partition sizes.
Lemma~\ref{lem:terminal} already treats the saturated cases on
both sides.  This proves Proposition~\ref{prop:placements}.

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Apply Proposition~\ref{prop:placements} to each nonempty block in
\eqref{eq:sorted}, using its physical component orientations.
Theorem~\ref{thm:contact} restores the spacings and all the
remaining hooks, and gives the claimed normalized Macdonald
positivity.  Taking the constant term in $\gamma$ gives the
Jack assertion.
\end{proof}

\section{Concluding remarks}\label{sec:examples}

\subsection{Interleaved rows}
Take $d\ge3$, $M=d+2$, $w=M+1$ and $\ell=d+3$. In one block let
\[
 a=(1,M,1,1^d),\qquad \rho=(w,M-1,0^{\ell-2}).
\]
Use consecutive start differences $M-1,0$ for the first three rows and
large gaps elsewhere. The first and third rows each meet the middle row
in one cell, at opposite ends. Deleting the two forced pairs leaves
growths $d,1^d$ and multiplier $(d+1,d-1)$, of classical multiplicity $d$
by the introduction. The complementary data
\[
 a^*=(M,1,M,M^d),\qquad \rho^*=(w^{\ell-2},2,0)
\]
have first differences $0,M-1$, the end differences of the original
block. Their multiplicity is also $d$ by Lemma~\ref{lem:contact-complement},
since $H=1$ at $Q=T$.

Add $w+1$ to every growth and every part of the first block, including
zeros. Concatenate the shifted partition and $\rho^*$. Place the two
triples first and then alternate rows from the two tails, as in
Figure~\ref{fig:blocks}. Keep the
four prescribed differences and use $4w$ for every other consecutive
difference, with last start zero. Both starts and ends are weakly
decreasing. All shifted growths exceed all complementary growths.
The sorted cut after $\ell$ rows is an equality, and \eqref{eq:sorted}
gives multiplicity $d^2$. Theorem~\ref{thm:blocks} gives both polynomial
signs in these unbounded ranks.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm]
\foreach \i/\v in {1/1,2/5,3/1,7/1,9/1,11/1}{
 \node[draw,circle,inner sep=1.5pt,minimum size=6mm] at (\i,0) {$\v$};}
\foreach \i/\v in {4/5,5/1,6/5,8/5,10/5,12/5}{
 \node[draw,rectangle,fill=black!10,inner sep=1.5pt,minimum size=6mm] at (\i,0) {$\v$};}
\foreach \i/\v in {1/4,2/0,4/0,5/4}{
 \draw[thick] (\i+.29,0)--(\i+.71,0);
 \node[font=\scriptsize] at (\i+.5,.36) {$\v$};}
\end{tikzpicture}
\caption{The rows in diagram order for $d=3$. Circles show growths
after subtraction of $w+1=7$ and squares show complementary growths.
Labels above the joins give start differences. All other consecutive
differences are $4w=24$. Sorting separates circles from squares.}
\label{fig:blocks}
\end{figure}

\subsection{A double column away from the longest row}
Return to growths $d,1^d$ and multiplier $(d+1,d-1)$.
Give two consecutive singleton rows equal starts, separating all other
rows widely. The remaining data after deletion are $d,1^{d-2}$ and
$(d,d-2)$. The largest growth now equals the first part, so the Schur
multiplicity is one. With two disjoint such pairs and $d\ge4$, the
reduced first part is $d-1$ and the coefficient vanishes by dominance.
Thus a change in the placement alone can lead to either outcome.

\subsection{Beyond the first excess}
For a horizontal strip, can one prove \eqref{eq:core-count} for
$\rho=(M+2,K-2)$ when $4\le K\le M+4$? Both $u=1$ and $u=2$
can now survive in \eqref{eq:core-divisors}. The first exchange need
no longer give a saturated target. Can a cut of size two remove both
lower terms of the triangular expansion while keeping the assignment
of distinct hooks?

A different question concerns \eqref{eq:contact-test}. Does it hold
for every block of width two with all growths one, including arbitrary
runs of equal starts? This would suffice for every two-row multiplier.
Indeed, transpose the three partitions. A growth greater than two
forces zero. Each growth two splits off against a part two by a sorted
equality, leaving only ones and a partition $(2^b,1^{\ell-2b})$ or a
forced column. At width two the joins are precisely equal starts, and
the two component orientations agree. The assertion about independent
gaps would imply the physical sign by Theorem~\ref{thm:contact}.
Transposition exchanges $Q,T$ and preserves the sign, since substituting
$(\alpha^{-1},\alpha\gamma)$ and multiplying by $\alpha^{2n}$ gives
the transposed normalization, which is polynomial.

\section*{AI statement}
GPT-6.3 Astra, Claude Opus~5.5 and Gemini Carbon assisted with the proofs, computations,
exposition and review. The author takes full responsibility for all
mathematical results and the contents of this manuscript.

\appendix
\section{The finite coefficient calculation}\label{sec:finite}

We prove Theorem~\ref{thm:finite} by computing \eqref{eq:jack-contact}
through size six and \eqref{eq:contact-test} through size five.
Only the size $m=|\rho|$ of a residual block \emph{before} optional
complementation is bounded.  In particular we keep a variable at
each free gap throughout the sign test.

\subsection{Cases}
Number the retained rows consecutively from $1$ to $r$.
For every positive composition $a$ of $m$ take every partition
$\rho\vdash m$ dominating $a^\downarrow$, padded to length $r$.
Set $W=\rho_1$.  For each $j=i+1$ take all integers
\[
             (a_j-a_i)_+\le\delta_i\le m_{ij}=\min(a_j,W-a_i).
\]
The upper endpoint represents the whole free range by
\eqref{eq:contact-gap}.  Every smaller value specifies a join.
Use both choices in \eqref{eq:contact-pairs} independently on each
nonsingleton component.  Thus for each $(a,\rho)$ there are
$\prod_{i=1}^{r-1}(1+d_{i,i+1})$ patterns and a pattern with $c$
nonsingleton components gives $2^c$ tests.  This includes saturated
growths even when a further cut could remove them.

\subsection{Integral projection}
In $r$ letters write
\[
 I_\rho=\sum_\beta u_\beta m_\beta=\sum_\tau c_\tau e_{\tau'},
 \qquad
 I_\rho=
 \begin{cases}
 C_\rho P_\rho &\text{for Macdonald},\\
 p^m J_\rho^{(1/p)} &\text{for Jack}.
 \end{cases}
\]
The initial coefficient $u_\rho$ is the lower hook product, using
$a+p(l+1)$ for a cell of arm $a$ and leg $l$ in the Jack case.
In decreasing lexicographic order for $\beta\prec\rho$ solve
\[
 (E(\rho)-E(\beta))u_\beta
   =\sum_{\beta\prec\sigma\preceq\rho}
      u_\sigma [X^\beta]\,D m_\sigma ,
\]
where $D$ is triangular with eigenvalues $E$.  For Macdonald use
$D_1$ from the proof of Lemma~\ref{lem:contact-complement}.
For each distinct permutation $b$ of $\sigma$ and shift index $i$,
start with $Q^{b_i}$.  For $j<i$ require $b_j\ge\beta_j$, multiplying
by $1$ at equality and by $1-T$ otherwise.  For $j>i$ require
$b_j\le\beta_j$, multiplying by $T$ at equality and by $T-1$
otherwise.  Sum the admissible contributions.  These rules expand
the operator in $X_1\gg\cdots\gg X_r$, where every transfer involving
$i$ is determined by the other exponent.

For Jack put $\partial_i=X_i\partial/\partial X_i$ and use
\[
 D=\sum_i\partial_i^2+
 p\sum_{i<j}\frac{X_i+X_j}{X_i-X_j}(\partial_i-\partial_j),
 \qquad E(\beta)=\sum_i\big(\beta_i^2+p(r+1-2i)\beta_i\big).
\]
Indeed at $Q=e^\varepsilon,T=e^{p\varepsilon}$ the first two
coefficients of $D_1$ are scalar on degree $m$, and twice its
quadratic coefficient gives $D$ up to a scalar.  Pairing the two
orders of distinct exponents $A>B$ gives $2p(A-B)$ at every interior
split.  Thus the right side of the triangular solve is
\[
 2p\sum_{i<j}\sum_{k=1}^{\beta_j}(\beta_i-\beta_j+2k)
             u_{(\beta+k\mathbf e_i-k\mathbf e_j)^\downarrow},
\]
with zero outside dominance and $\mathbf e_i$ the unit vectors.
Both solves check exact polynomial division, including the last
coefficient for Jack at degree bound $m$.  Finally
$[X^\beta]e_{\tau'}$ counts zero-one matrices with margins
$\beta,\tau'$.  Enumerate by successive columns and invert this
unitriangular matrix to get $c_\tau$.

\subsection{Vertical recurrence}
For each $a^\downarrow\preceq\tau\preceq\rho$ pad $\tau'$ on the
left with zeros to length $W$.  At a state with $w$ steps left and
remaining growths $h$, compute the sum of vertical path weights
multiplied by $D^w/H$, both taken at this state. Simplify the
recurrence at independent gaps before imposing joins, since $H$
can vanish at an intermediate composition. The terminal
value is one at zero remaining growth.  For the next column of
height $l$ sum over bit vectors $v$ with
$\sum v_i=l$ and $0\le h_i-v_i\le w-1$.  Pass to $h-v$ and multiply
each $x_i$ by $Q^{v_i}$.  Weight the child value by the product
of the entries below over pairs $i<j$.

Write $a=h_i,b=h_j$ locally and $z=x_i/x_j$.  In the table each
factor $z+c+dp$ stands for $1-zQ^cT^d$ in the multiplicative
calculation.  For Jack it is literal with $z$ the additive gap.
Exponents in braces are indicators.
\[
\begin{array}{c|l}
 v_i v_j & \text{pair multiplier}\\[2pt] \hline
 00 & ((z+w-b)(z+a-w))^{\{a+b\ge w\}}\\
 11 & ((z+a)(z-b))^{\{a+b\le w\}}\\[3pt]
 10 & \dfrac{z-\min(b,w-a)}{z}\,((z+p)(z+1-p))^{\{a\le b\}}\\[8pt]
 01 & \dfrac{z+\min(a,w-b)}{z}\,((z-p)(z-1+p))^{\{a\ge b\}}
\end{array}
\]
Indeed the pair contribution is
$V(z)^{(1-v_i)v_j}(H'_{ij}/H_{ij})(D^w_{ij}/(D^{w-1}_{ij})')$,
where primes denote child data.  For equal bits the reference
strings cancel.  For $10$ the first two factors give $V(Qz)$ if
$a\le b$ and one otherwise, and for $01$ they give $V(z)$ if
$a\ge b$ and one otherwise.  Cancelling the strings in
\eqref{eq:trim-den} gives the table.  A pair involving $0$ or $w$
has multiplier one for every feasible choice.  For each other
pair use the common denominator $z$ in the table convention,
dividing only after summing the children.

Combine the initial values with weights $c_\tau$.  This gives
$C_\rho D^W R_\rho$ or its additive counterpart.  Divide out the
omitted exterior factors, multiply by the $W_C$ from
\eqref{eq:hook-slots} on \eqref{eq:contact-pairs}, and divide out
all internal factors of $D^W$.  This is precisely \eqref{eq:contact}
or \eqref{eq:jack-contact}.  In the multiplicative case apply
$(-1)^{h_B}$ and translate every variable by one using the binomial
theorem.  Check total order at least $h_B$ as well as the signs.

\subsection{Exact arithmetic}
At a state put $d=2\sum_{i<j}\min(h_i,h_j,w-h_i,w-h_j)\le m(r-1)$.
Use the canceled recurrence at independent gaps before specializing
to the given pattern. Intermediate states need not be partitions.
For Jack the state polynomial has degree at most $d$ in $p$ and
the free gaps.  Indeed \eqref{eq:generic-integrality} for elementary
products gives this bound by taking the order-$d$ limit at independent
gaps as in \eqref{eq:jack-contact}, before specializing the gaps by
affine substitution.  For $0<h_i,h_j<w$ in different components
the current gap has positive constant.  Indeed its constant is at least
\[
 \min(a_j,W-a_i)+(a_i-h_i)-(a_j-h_j)
 \ \ge\ \min(h_j,w-h_i)>0,
\]
since $0\le a_k-h_k\le W-w$ in every row.  Thus a divisor with
zero constant is internal and equals
$(j-i)p$.  With $b$ such divisors retain numerator degrees through
$d+b$.  Divide first by nonzero-constant factors in increasing degree,
then shift down once per pure $p$ factor, checking integral quotients.
This recovers every degree through $d$.  Projection adds at most $m$.
For the exterior divisions use the last intervening free gap as a
monic pivot.  The internal divisions are univariate in $p$ at each
fixed gap monomial.  Both check zero remainders.

For $v$ variables the graded array index of exponent $e$ is
$1+\sum_{k=1}^v\binom{e_k+\cdots+e_v+v-k}{v-k+1}$, the rank by
successive suffix totals starting at one.  Thus degrees through $L$
use $\binom{L+v}{v}$ slots.  There are at most $\binom{r-v+1}{2}$
internal pairs, since $v$ is the number of components.  Hence
$L\le30+15$, $v\le6$ suffice before the univariate hook calculation.

For Macdonald start with generic successive ratios
$Q^{a_{i+1}}T Z_i$ and replace $Z_i$ by $Q^{\delta_i-a_{i+1}}$
times the free variable, or just that power at a join.
Divide by $1-M$ in descending monomial order, subtracting the
exponent of $M$ at each step.  Its $T$-degree is positive for
every such divisor.  Check zero remainders and nonnegative final
exponents.  The key for $Q^A T^B\prod Z_i^{e_i}$ is
\[
       A+2^{16}B+\sum_{i=1}^{r-1}2^{25+9(i-1)}e_i .
\]
Remove the signed low field $A$ before reading the nine-bit fields.
The following bounds ensure separation.

At generic starts a current pair ratio has $Q$-exponent between
zero and $m$ and $T$-exponent $j-i$.  Each $V$ and its reciprocal
are bounded at infinity in any one variable with the others generic,
by \eqref{eq:vertical}.  Thus $D^w$ bounds the state degrees by
$(10d,4d,d)$ in $Q,T$ and any gap, with $d\le20$.  A common
numerator adds at most $3\binom52$ factors of degrees at most
$(10,5,1)$.  In projection the lower hooks start at degrees at most
$(10,15)$ and each of at most six strict descents among the seven
possible partitions adds at most $(5,4)$.  Exact polynomial division
cannot increase either degree.  Hence the projected bounds are
$(240,119,20)$.

Gap substitution changes $A$ by at most $4\cdot20\cdot5$.
In either orientation $\theta_1\le m-1$, since successive differences
are less than the next growth for $+$ and the preceding growth for
$-$.  Thus the component hooks add at most $r(3m-2)\le65$ factors
of degrees at most $(9,5)$.  This gives $B\le444$.  Each division
shift decreases $B$ while changing $A$ by at most ten.  Consequently
$|A|<6000$, every gap exponent is at most 50 even in intermediate
products, and the key fits in 64 signed bits.

In both calculations each state list uses at most six base-eight
digits in a 24-bit field.  Coefficient operations use checked
64- or 128-bit integers, with arbitrary precision for the final
Jack hook calculation at joins and on overflow in the last two
Macdonald translations.  The per-pattern Jack counters fit in
32 signed bits.  Without joins there are at most $\binom{42}{6}$
terms.  With joins there are at most four gap variables of total
degree at most 36, at most $36+6(3\cdot6-2)=132$ powers of $p$
above the constant, and at most eight orientations, giving the bound
$8\cdot133\binom{40}{4}$.  The corresponding Macdonald bound is
$4\cdot6000\cdot445\cdot21^4$, within 64 signed bits.

\subsection{Results}
The ancillary files include three transcripts and \texttt{check.py},
which reconstructs the patterns and checks the counts in the transcripts.
The three C\# programs in the full computation supplement perform the
symbolic calculations. The counts below
refer to auxiliary polynomials.  Tests count orientations separately,
including repeated values.  A pattern gives zero for all orientations
or none, since every $W_C$ is nonzero.
\[
\begin{array}{lrrrrr}
 \toprule
 &\text{Patterns}&\text{Tests}&\text{Zero tests}&
 \text{Positive terms}&\text{Negative terms}\\
 \midrule
 \text{Jack, free gaps only}&319&319&0&15\,924\,740&0\\
 \text{Jack, at least one join}&1\,914&4\,788&2\,292&14\,430\,138&0\\
 \text{Macdonald, all gaps}&462&918&434&216\,495\,468&0\\
 \bottomrule
\end{array}
\]
The $2^{m-1}$ compositions arise by choosing cuts among $m$ ones.
The partition and gap loops above therefore exhaust the required
blocks.  The nonnegative coefficients give the two local tests,
with the Jack homogeneous part recovered by \eqref{eq:jack-contact}.
Combining these blocks with those of Proposition~\ref{prop:placements}
in Theorem~\ref{thm:contact} proves Theorem~\ref{thm:finite}.

\end{document}